\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{booktabs,longtable,array}
\usepackage{xcolor,listings}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples to two conjectures of Kac},pdfauthor={Qiyue Tang}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\newtheorem*{conjecture}{Conjecture (Kac, 1974)}
\newcommand{\kk}{\mathbb C}
\newcommand{\A}{\mathbb A}
\newcommand{\Der}{\operatorname{Der}}
\newcommand{\ad}{\operatorname{ad}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\Frac}{\operatorname{Frac}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Lie}{\mathcal L}
\newcommand{\mm}{\mathfrak m}
\newcommand{\ww}{\mathfrak w}
\newcommand{\ssub}{\mathfrak s}
\newcommand{\hh}{\mathfrak h}
\newcommand{\kc}{\mathfrak k}
\newcommand{\po}[2]{\{#1,#2\}}
\newcommand{\jb}[2]{\langle #1,#2\rangle}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {1.6\baselineskip}{.7\baselineskip}{\normalfont\centering\bfseries}}
\renewcommand{\@seccntformat}[1]{\S\,\csname the#1\endcsname.\enspace}
\makeatother
\title[Counterexamples to two conjectures of Kac]{Counterexamples to two conjectures of Kac}
\author{Qiyue Tang}
\address{Zhili College, Tsinghua University, Beijing 100084, China}
\email{tangqy24@mails.tsinghua.edu.cn}
\date{28 November 2026}

\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\diag}{diag}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb Z_{\geq0}}
\renewcommand{\thepart}{\Roman{part}}
\makeatletter
\renewcommand{\part}{\@startsection{part}{0}{\z@}%
  {2\baselineskip}{.8\baselineskip}{\normalfont\centering\bfseries}}
\renewcommand{\@seccntformat}[1]{%
  \ifcsname #1@cntformat\endcsname
    \csname #1@cntformat\endcsname
  \else
    \S\,\csname the#1\endcsname.\enspace
  \fi}
\def\part@cntformat{\thepart.\enspace}
\makeatother

\begin{document}
\begin{abstract}
We give counterexamples to Kac's 1974 conjecture on dense simple subalgebras
and his 1980 conjecture on prehomogeneous quiver representations.
\end{abstract}
\maketitle

\part{Dense simple subalgebras}\label{part:lie}

\section{Introduction}\label{lie:sec:introduction}

The four polynomial Cartan series come from the classical geometry of
infinite transformation groups. Cartan's 1909 paper \cite{Car09} identifies
four simple transitive types: arbitrary transformations, transformations
preserving volume, transformations preserving a nondegenerate alternating
two-form, and contact transformations. Their infinitesimal versions give
the series $W$, $S$, $H$, and $K$. Guillemin and Sternberg \cite{GS64}
developed an algebraic formulation using Taylor expansions of vector
fields at a point. Formal vector fields carry a filtration by order of
vanishing, and closed transitive subalgebras describe the corresponding
formal local geometry.

Kac studied filtered Lie algebras with associated graded algebras of
Cartan type in \cite{Kac74}. Let a subring of a formal power-series ring
contain the coordinates and be stable under their partial derivatives.
Over an algebraically closed field of characteristic zero, his Theorem~3
realizes every infinite-dimensional
primitive transitive subalgebra of its vector-field algebra as a dense
subalgebra of a Cartan algebra. For polynomial coefficients, density
means that every vector field can be matched to any finite Taylor order
at the distinguished origin. At the end of \S9, Kac proposed the following
conjecture \cite[p.~834]{Kac74}.

\begin{conjecture}
A simple subalgebra dense in a simple Cartan algebra over a polynomial
ring coincides with the ambient algebra.
\end{conjecture}

For $W_n$, Kac also gives the dense subalgebra of fields vanishing at
a point $\xi\ne0$. Choose a linear function $\ell$ with
$\ell(0)=0$ and $\ell(\xi)=1$. For every $N\ge1$ and $D\in W_n$,
the field $(1-\ell^N)D$ vanishes at $\xi$ and agrees with $D$
through Taylor degree $N-1$ at the origin. The fields vanishing at
$\xi$ to order at least two form a proper nonzero ideal: bracketing
with a field vanishing to first order preserves this condition.
Simplicity is therefore the additional restriction in the conjecture.

\begin{theorem}\label{lie:thm:main}
Over $\mathbb C$, each of the Lie algebras
\[
 W_n\quad(n\ge2),\qquad S_n\quad(n\ge2),\qquad
 H_{2m}\quad(m\ge1),\qquad K_{2m+1}\quad(m\ge1)
\]
contains an explicitly defined proper, infinite-dimensional, simple Lie
subalgebra dense in its natural filtration. Consequently, Kac's conjecture
is false in all four standard simple Cartan series in these dimensions.
\end{theorem}

We use the convention $S_2=H_2$. Kac's special series begins in dimension
three because the two-dimensional case coincides with the Hamiltonian
series. In dimension one, every infinite-dimensional simple subalgebra of
the polynomial Witt algebra $W_1$ equals $W_1$, by Bell and Buzaglo
\cite[Proposition~4.3]{BB25}. Thus dimension two is the first possible
Witt case.

Kac also related the Witt problem to polynomial maps with constant
nonzero Jacobian, now called Keller maps. The three-dimensional map
recorded in \cite[Eq.~(2)]{Sha26} has determinant $-2$ and identifies
distinct points. Its pullback on vector fields, its volume-preserving
restriction, and its cotangent and contact lifts give proper dense simple
subalgebras of $W_n,S_n$ for $n\ge3$ and of $H_{2m},K_{2m+1}$ for
$m\ge3$. These constructions are detailed in Section~\ref{lie:sec:keller}.
The constructions below use a single affine quadric throughout the
ranges of Theorem~\ref{lie:thm:main}, including
$W_2,H_2,H_4,K_3$, and $K_5$.

The common coefficient algebra is
\begin{equation}\label{lie:eq:Bintro}
 B=\kk[a,b,c]/(ab-c(c-1))
 \ \lhook\joinrel\longrightarrow\ \kk[t,y],\qquad
 (a,b,c)\longmapsto(t+t^2y,y,1+ty).
\end{equation}
The quadric $\Spec B$ is smooth, and the displayed map identifies the
affine plane with an open subset of it. The element $t$ does not belong
to $B$, although elements of $B$ represent every finite Taylor expansion
at the plane's origin. Restriction of global vector fields from the
quadric consequently combines a global extension condition with
arbitrary local jets. Polynomial products give the Witt examples in
higher dimension. Hamiltonian fields, exact volume-preserving fields,
and a contact form on the corresponding products give the other three
series.

The simplicity of vector fields on smooth affine varieties has a
separate history. Jordan \cite{Jor86,Jor00} studied ideals in derivation Lie
algebras, and Siebert \cite{Sie96} related their ideal structure to affine
geometry. Billig and Futorny \cite[Theorem~1.1]{BF18} give a direct proof
of the resulting criterion: over an algebraically closed field of
characteristic zero, the vector-field Lie algebra of a positive-dimensional
irreducible affine variety is simple exactly when the variety is smooth.
The Witt construction uses this setting on the quadric and its products.

The Hamiltonian algebra of the quadratic surface is also an established
simple Lie algebra. Gotay, Grabowski, and Kaneshige \cite{GGK02} study
polynomial Poisson algebras on coadjoint orbits of real semisimple Lie
groups. They obtain the decomposition into constants and the derived
algebra and prove that, for semisimple orbits, every Lie ideal is central
or contains the derived algebra. For smooth Danielewski surfaces,
Leuenberger and Regeta
\cite{LR22} prove simplicity of the Lie algebra generated by locally
nilpotent vector fields. Dubouloz, Kunyavskii, and Regeta
\cite[Proposition~7 and Corollary~4]{DKR21} identify this algebra with the
derived Hamiltonian algebra and compute its codimension. Their result
gives simplicity of the full Hamiltonian algebra when the defining
polynomial has degree two, as in \eqref{lie:eq:Bintro}.

For the special series, contraction with the volume form identifies
volume-preserving fields with closed forms and exact fields with exact
forms. Donzelli \cite{Don14} studies the resulting quotient through
algebraic de Rham cohomology. On the product of the quadric with an
affine line, this distinction determines the simple subalgebra used in
dimension three. In higher dimensions, every global volume-preserving
field on the products considered here is exact. Sections~\ref{lie:sec:prelim} and~\ref{lie:sec:quadric} give
the polynomial and geometric preliminaries;
Sections~\ref{lie:sec:witt}--\ref{lie:sec:contact} prove the four constructions.

\section{Polynomial Cartan algebras and their topology}\label{lie:sec:prelim}

Throughout Part~\ref{part:lie}, all algebras and derivations are over $\mathbb C$. For a commutative
algebra $R$, write $\Der(R)=\Der_{\kk}(R)$, with bracket
$[D,Z]=D\circ Z-Z\circ D$. In any Lie algebra,
$\ad_u(v)=[u,v]$. A Lie algebra is simple if it is nonabelian and
its only Lie ideals are zero and the whole algebra.

Let $\Omega_R^1$ be the module generated by the symbols $df$, $f\in R$,
subject to linearity, $d\lambda=0$ for $\lambda\in\kk$, and
$d(fg)=f\,dg+g\,df$. Put $\Omega_R^0=R$ and
$\Omega_R^q=\bigwedge_R^q\Omega_R^1$. The exterior derivative $d$
satisfies $d^2=0$ and
$d(\beta\wedge\gamma)=d\beta\wedge\gamma+(-1)^q\beta\wedge d\gamma$
for $\beta\in\Omega_R^q$. Contraction $\iota_D$ is the degree $-1$
antiderivation determined by $\iota_D(f)=0$ and $\iota_D(df)=D(f)$.
The Lie derivative is $\Lie_D=d\iota_D+\iota_Dd$.
For a generator $\Omega$ of a free module of top-degree forms, define
$\diver_\Omega D$ by $\Lie_D\Omega=(\diver_\Omega D)\Omega$.
Since $df\wedge\iota_D\Omega=D(f)\Omega$,
\begin{equation}\label{lie:eq:divproduct}
 \diver_\Omega(fD)=D(f)+f\diver_\Omega D.
\end{equation}

Write $A_n=\kk[x_1,\ldots,x_n]$ and
$W_n=\Der(A_n)=\bigoplus_{i=1}^n A_n\partial_{x_i}$.
Subscripts on functions denote partial derivatives.
In each ambient polynomial ring, $\mm$ denotes the ideal generated by
its displayed coordinate variables, so it is the ideal of the origin.
For a multi-index $\nu=(\nu_1,\ldots,\nu_n)\in\mathbb Z_{\ge0}^n$,
write $|\nu|=\sum_i\nu_i$, $\nu!=\prod_i\nu_i!$,
$x^\nu=\prod_i x_i^{\nu_i}$, and
$\partial^\nu=\prod_i\partial_{x_i}^{\nu_i}$.

For the standard volume form $\Omega_0=dx_1\wedge\cdots\wedge dx_n$, put
\begin{equation}\label{lie:eq:Sdef}
 S_n=\left\{\sum_i f_i\partial_{x_i}:\sum_i\partial_{x_i}f_i=0\right\}.
\end{equation}
Equivalently, $D\in S_n$ if and only if $d(\iota_D\Omega_0)=0$.
For coordinates $(q_1,p_1,\ldots,q_m,p_m)$, set
\[
 \omega_0=\sum_i dq_i\wedge dp_i,\qquad
 \po{f}{g}=\sum_i(f_{q_i}g_{p_i}-f_{p_i}g_{q_i}).
\]
Set $H_{2m}=\{D\in W_{2m}:\Lie_D\omega_0=0\}$.
The Hamiltonian field
$X_f=\po{f}{-}=\sum_i(f_{q_i}\partial_{p_i}-f_{p_i}\partial_{q_i})$
satisfies $\iota_{X_f}\omega_0=-df$. Its commutator is determined by
\begin{align*}
 [X_f,X_g](q_i)
 &=-\po{f}{g_{p_i}}+\po{g}{f_{p_i}}
   =-\partial_{p_i}\po{f}{g},\\
 [X_f,X_g](p_i)
 &=\po{f}{g_{q_i}}-\po{g}{f_{q_i}}
   =\partial_{q_i}\po{f}{g}.
\end{align*}
Hence $[X_f,X_g]=X_{\po{f}{g}}$; applying this equality to a function
gives the Jacobi identity for $\po{-}{-}$. The kernel of $f\mapsto X_f$
consists of the constants.

\begin{lemma}[Polynomial homotopy]\label{lie:lem:poincare}
Let $\beta$ be a closed polynomial $r$-form on $\A^n$, with $r>0$.
Write $\beta=\sum_{d\ge0}\beta_d$, where the coefficients of $\beta_d$
are homogeneous of degree $d$, and let $\mathcal R=\sum_i x_i\partial_{x_i}$.
Then
\begin{equation}\label{lie:eq:homotopy}
 \gamma=\sum_{d\ge0}\frac{\iota_{\mathcal R}\beta_d}{d+r}
 \quad\text{satisfies}\quad d\gamma=\beta.
\end{equation}
\end{lemma}
\begin{proof}
Each $\beta_d$ is closed, because the components of $d\beta_d$ have
distinct coefficient degrees. On each monomial form,
\[
 \Lie_{\mathcal R}(x^\nu\,dx_{i_1}\wedge\cdots\wedge dx_{i_r})
 =(|\nu|+r)x^\nu\,dx_{i_1}\wedge\cdots\wedge dx_{i_r},
\]
because $\mathcal R(x^\nu)=|\nu|x^\nu$ and
$\Lie_{\mathcal R}dx_i=d(\mathcal R x_i)=dx_i$.
Thus it acts on $\beta_d$ as multiplication by $d+r$. Cartan's formula
gives $d\iota_{\mathcal R}\beta_d=(d+r)\beta_d$. The sums are finite and
the displayed denominators are nonzero.
\end{proof}

If $D\in H_{2m}$, then $\iota_D\omega_0$ is closed. The lemma gives
$\iota_D\omega_0=-df$ for a polynomial $f$. The nondegeneracy of
$\omega_0$ implies $D=X_f$. Therefore
\begin{equation}\label{lie:eq:Hdef}
 H_{2m}\cong(A_{2m}/\kk,\po{-}{-}).
\end{equation}

For contact coordinates $(t,p_1,q_1,\ldots,p_m,q_m)$ put
\begin{equation}\label{lie:eq:contactform}
 \alpha_0=dt+\sum_i p_i\,dq_i,
 \qquad
 K_{2m+1}=\{D\in W_{2m+1}:\Lie_D\alpha_0\in A_{2m+1}\alpha_0\}.
\end{equation}
For a polynomial $f$, define
\begin{equation}\label{lie:eq:contactX}
 Y_f=\left(f-\sum_i p_i f_{p_i}\right)\partial_t
       +\sum_i f_{p_i}\partial_{q_i}
       +\sum_i(p_i f_t-f_{q_i})\partial_{p_i}.
\end{equation}
The equality $\alpha_0(Y_f)=f$ follows by cancellation of
$\sum_i p_if_{p_i}$. Moreover,
\begin{align*}
 \iota_{Y_f}d\alpha_0
 &=\sum_i\bigl((p_if_t-f_{q_i})dq_i-f_{p_i}dp_i\bigr),\\
 \Lie_{Y_f}\alpha_0
 &=df+\iota_{Y_f}d\alpha_0
   =f_t\left(dt+\sum_i p_i\,dq_i\right)=f_t\alpha_0.
\end{align*}
Conversely, if $D$ is a contact field, write $f=\alpha_0(D)$.
The equation $df+\iota_Dd\alpha_0=\lambda\alpha_0$ gives
$\lambda=f_t$, $D(q_i)=f_{p_i}$, and
$D(p_i)=p_if_t-f_{q_i}$; its remaining coefficient is then determined
by $\alpha_0(D)=f$. Hence $f\mapsto Y_f$ is a linear bijection onto
$K_{2m+1}$.

The corresponding bracket on functions is
\begin{equation}\label{lie:eq:jacobi}
 \jb{f}{g}=Y_f(g)-g f_t,\qquad [Y_f,Y_g]=Y_{\jb{f}{g}}.
\end{equation}
The identity $[\Lie_D,\Lie_Z]=\Lie_{[D,Z]}$ holds on functions and
their differentials, and hence on all forms. Therefore
\[
 \Lie_{[Y_f,Y_g]}\alpha_0
 =[\Lie_{Y_f},\Lie_{Y_g}]\alpha_0
 =(Y_f(g_t)-Y_g(f_t))\alpha_0,
\]
so $[Y_f,Y_g]$ is contact. Moreover,
$\alpha_0([Y_f,Y_g])=Y_f(g)-(\Lie_{Y_f}\alpha_0)(Y_g)$.
We reserve $\po{-}{-}$ for the Poisson bracket and
$\jb{-}{-}$ for this contact bracket.

\begin{lemma}\label{lie:lem:topology}
Let $L$ be a Lie subalgebra of $W_n$ whose evaluation at the origin
is surjective. Set
$L_0=\{D\in L:D(0)=0\}$, $L_{-1}=L$, and
\[
 L_j=\{D\in L_{j-1}:[D,L]\subset L_{j-1}\}\quad(j\ge1).
\]
For $\mm=(x_1,\ldots,x_n)$ one has
\begin{equation}\label{lie:eq:natural}
 L_j=L\cap\mm^{j+1}W_n\qquad(j\ge0).
\end{equation}
Consequently, a subalgebra $M\subset L$ is dense in this topology if for
each $D\in L$ and each $r\ge1$ it contains an element congruent to $D$
modulo $\mm^rW_n$.
\end{lemma}
\begin{proof}
The assertion is the definition for $j=0$. Suppose it is known for
$j-1$. Bracketing a field whose coefficients vanish to order $j+1$
with a polynomial field gives coefficients vanishing to order at least
$j$. This proves one inclusion. Conversely, let $D\in L_{j-1}$ have a
nonzero homogeneous coefficient part of degree $j$. For a field
$Z\in L$, the degree $j-1$ part of $[D,Z]$ is minus the directional
derivative of that part along $Z(0)$. Evaluation is surjective and a
nonzero positive-degree polynomial in characteristic zero has a nonzero
partial derivative. Thus some $[D,Z]$ does not lie in $L_{j-1}$.
This proves the other inclusion and the density criterion.
\end{proof}

All four ambient algebras have surjective evaluation. In the contact
case, $Y_1(0)=\partial_t$, $Y_{p_i}(0)=\partial_{q_i}$, and
$Y_{q_i}(0)=-\partial_{p_i}$. Equation~\eqref{lie:eq:natural} is the
natural-filtration topology used in \cite[\S\S0,1,9]{Kac74}. The usual
contact grading assigns weight two to $t$ and weight one to $p_i,q_i$;
its filtration gives the same topology, since a monomial of ordinary
degree $d$ has weighted degree between $d$ and $2d$.

\section{The common affine quadric}\label{lie:sec:quadric}

Inside $A_2=\kk[t,y]$ set
\begin{equation}\label{lie:eq:gens}
 a=t+t^2y,\qquad b=y,\qquad c=1+ty,\qquad h=2c-1.
\end{equation}
We identify the algebra in \eqref{lie:eq:Bintro} with its image in $A_2$.
To justify the presentation, the polynomial $ab-c(c-1)$ is primitive
and linear in $a$ over the unique factorization domain $\kk[b,c]$;
$b$ and $c(c-1)$ are relatively prime. It is therefore irreducible.
After inverting $b$, its quotient is $\kk[b,b^{-1},c]$. The substitution
$b=y$, $c=1+ty$ gives an isomorphism
$\kk[b,b^{-1},c]\to\kk[y,y^{-1},t]$, with inverse
$y\mapsto b$, $t\mapsto(c-1)/b$. The quotient is a domain and injects
into its localization, which proves the claimed embedding. Also
$t=(c-1)/b$ in the fraction field, so
\begin{equation}\label{lie:eq:fraction}
 \Frac(B)=\kk(t,y),\qquad h^2-4ab=1.
\end{equation}

The quadric $Q=\Spec B$ is smooth: the partial derivatives
$b,a,-h$ of its equation cannot vanish simultaneously, by
\eqref{lie:eq:fraction}. The map $\A^2\to Q$ identifies $\A^2$ with
$Q\setminus V(b,c)$, where $V(b,c)$ is the common zero set of $b,c$.
Write $D(u)$ for the locus where a function $u$ is nonzero.
The inverse map is $y=b$ and $t=(c-1)/b$ on $D(b)$, and
$t=a/c$ on $D(c)$. The relation $ab=c(c-1)$ makes these formulas
agree on $D(bc)$. On $D(b)$ one obtains $1+ty=c$ and $tc=a$.
On $D(c)$ one obtains $ty=c-1$ and $tc=a$. Thus both recover
\eqref{lie:eq:gens}. Conversely, $b=y$ and $c=1+ty$ never vanish
simultaneously on $\A^2$, so the domains cover exactly the image.

\begin{lemma}\label{lie:lem:missingjets}
One has $t\notin B$. For every integer $N\ge1$, the polynomial
\begin{equation}\label{lie:eq:jet}
 t_N=a\sum_{j=0}^{N-1}(1-c)^j\in B
 \quad\text{satisfies}\quad
 t_N=t\bigl(1-(-ty)^N\bigr).
\end{equation}
In particular,
\begin{equation}\label{lie:eq:jeterror}
 t_N-t=(-1)^{N+1}t^{N+1}y^N\in(t,y)^{2N+1},
\end{equation}
and $B\to A_2/(t,y)^r$ is
surjective for every $r\ge1$.
\end{lemma}
\begin{proof}
If $t$ belonged to $B$, the identity $bt=c-1$ would hold there.
Its image in $B/(b,c)=\kk[a]$ would read $0=-1$, which is impossible.
For the second assertion, use $a=tc$ and the finite geometric-series
identity $c\sum_{j=0}^{N-1}(1-c)^j=1-(1-c)^N$.
For $P(t,y)=\sum_{i\ge0}p_i(y)t^i$, one has
\[
 P(t_N,y)-P(t,y)
 =(t_N-t)\sum_{i\ge1}p_i(y)
                 \sum_{\ell=0}^{i-1}t_N^{i-1-\ell}t^\ell.
\]
Choosing $2N+1\ge r$ proves surjectivity.
The same argument works after adjoining any number of independent
polynomial variables.
Differentiation also gives the exact identity
\begin{equation}\label{lie:eq:jetdiff}
 dt_N-dt=(-1)^{N+1}
 \bigl((N+1)t^Ny^N\,dt+Nt^{N+1}y^{N-1}\,dy\bigr).
\end{equation}
\end{proof}

Put $g=3t^2+2t^3y$ and define
\begin{equation}\label{lie:eq:frame}
 E=\partial_t,\qquad T=g\partial_t+\partial_y,\qquad
 \eta=h\,da-4a\,dc.
\end{equation}
Their values on the generators are
\begin{equation}\label{lie:eq:frametable}
\begin{array}{c|ccc}
 &a&b&c\\\hline
 E&h&0&b\\
 T&4a^2&1&ah
\end{array}
\qquad [E,T]=6aE.
\end{equation}
Indeed, $E(a)=1+2ty=h$, $E(b)=0$, and $E(c)=y=b$, while
\begin{align*}
 T(a)&=(3t^2+2t^3y)(1+2ty)+t^2
       =4t^2+8t^3y+4t^4y^2=4a^2,\\
 T(b)&=1,\qquad
 T(c)=3t^2y+2t^3y^2+t=(t+t^2y)(1+2ty)=ah,\\
 [E,T]&=(\partial_tg)E=(6t+6t^2y)E=6aE.
\end{align*}
These values show that $E$ and $T$ preserve $B$.

Differentiating the relation gives $b\,da+a\,db=h\,dc$. Together with
\eqref{lie:eq:fraction}, this yields the two exact identities
\begin{equation}\label{lie:eq:coframe}
 da=h\eta+4a^2db,\qquad dc=b\eta+ah\,db.
\end{equation}
For the first identity, use
$h\eta+4a^2db=h^2da-4a(b\,da+a\,db)+4a^2db=da$.
For the second, use
$b\eta+ah\,db=h(b\,da+a\,db)-4ab\,dc=dc$.
The evaluations are
\[
 \eta(E)=h^2-4ab=1,\qquad
 \eta(T)=4a^2h-4a^2h=0,\qquad db(E)=0,\quad db(T)=1.
\]
Thus
\begin{equation}\label{lie:eq:free}
 \Omega_B^1=B\eta\oplus B\,db,\qquad
 \Der(B)=BE\oplus BT.
\end{equation}
If $D(a)=u$, $D(b)=v$, and $D(c)=w$, the relation
$bu+av=hw$ gives the explicit expression
\begin{equation}\label{lie:eq:derexpression}
 D=(hu-4aw)E+vT.
\end{equation}
Its values on $a,b,c$ are $u,v,w$: the first is
$h^2u-4ahw+4a^2v=(h^2-4ab)u$, and the third is
$h(bu+av)-4abw=(h^2-4ab)w$.

The volume form and its chart expressions are
\begin{equation}\label{lie:eq:etaomega}
 \omega=\eta\wedge db=dt\wedge dy,\qquad
 \eta=dt-g\,dy,\qquad d\eta=-6a\,\omega.
\end{equation}
Indeed, $da=h\,dt+t^2dy$ and $dc=y\,dt+t\,dy$, so
\[
 \eta=(h^2-4ay)dt+(ht^2-4at)dy=dt-g\,dy.
\]
Moreover, \eqref{lie:eq:coframe} gives
$da\wedge dc=a(h^2-4ab)\eta\wedge db=a\omega$, and hence
\[
 d\eta=2dc\wedge da-4da\wedge dc=-6a\omega.
\]
The form $\omega$ generates $\Omega_B^2$.

For every $r\ge0$ put
\begin{equation}\label{lie:eq:Rr}
 R_r=B[z_1,\ldots,z_r],\qquad
 \Omega_r=\omega\wedge dz_1\wedge\cdots\wedge dz_r.
\end{equation}
The forms $\eta,db,dz_1,\ldots,dz_r$ and the derivations
$E,T,\partial_{z_1},\ldots,\partial_{z_r}$ are dual bases over $R_r$.
Here $E,T$ annihilate the $z_i$. Since
$\iota_E\omega=db$ and $\iota_T\omega=-\eta$,
\eqref{lie:eq:etaomega} gives
$\diver_{\Omega_r}E=0$, $\diver_{\Omega_r}T=6a$, and
$\diver_{\Omega_r}\partial_{z_i}=0$. Thus \eqref{lie:eq:divproduct} yields
\begin{equation}\label{lie:eq:framediv}
 \diver_{\Omega_r}\left(AE+CT+\sum_i U_i\partial_{z_i}\right)
 =E(A)+T(C)+6aC+\sum_i\partial_{z_i}U_i.
\end{equation}

\begin{lemma}\label{lie:lem:difsimple}
The ring $B$ has no nonzero proper associative ideal stable under all
its derivations. The same holds for $B[z_1,\ldots,z_r]$ for every $r\ge0$.
\end{lemma}
\begin{proof}
Besides $E$, consider the global derivation
\begin{equation}\label{lie:eq:F}
 F=hT-4a^2E=-t^2\partial_t+h\partial_y.
\end{equation}
It acts on $(a,b,c)$ as $(0,h,a)$. Let $I$ be a nonzero associative
ideal of $B$ stable under $E,F$. For $0\ne u\in I$, applying $E$
exactly $\deg_t u$ times gives a nonzero $P(y)\in I$. On $\kk[y]$,
$EF=2y\partial_y$. If $P=\sum_{j\in S}P_jy^j$ with each $P_j\ne0$,
choose $k\in S$. The operator
\[
 \prod_{j\in S\setminus\{k\}}
 \frac{\frac12 EF-j}{k-j}
\]
sends $P$ to $P_ky^k$. Consequently $y^k\in I$ for some $k\ge0$.
For $k>0$,
$F(y^k)=ky^{k-1}h$ lies in $I$. Multiplication by $h$ and
$h^2=1+4ay$ give
\[
 y^{k-1}=\frac1k hF(y^k)-4ay^k\in I.
\]
Repeated descent gives $1\in I$.

For $B[z_1,\ldots,z_r]$, a nonzero ideal stable under all derivations
can be differentiated successively to its highest current degree in each $z_i$.
At each step the result is nonzero in characteristic zero, and the final
result lies in $B$. The intersection with $B$ is stable under $E,F$,
so the preceding argument applies.
\end{proof}

\section{The Witt series}\label{lie:sec:witt}

We use Jordan's derivation criterion \cite{Jor86,Jor00}, with the bracket
identities in \cite[Lemmas~2.2--2.5]{BF18}.

\begin{lemma}\label{lie:lem:jordan}
Let $R$ be a commutative $\kk$-algebra that is a domain, and let
$0\ne L\subset\Der_\kk(R)$ be both a Lie subalgebra and an $R$-submodule.
If $R$ has no nonzero proper $L$-stable associative ideal, then $L$ is
a simple Lie algebra.
\end{lemma}
\begin{proof}
Let $0\ne J\lhd L$ and choose $0\ne\mu\in J$. For any $f,u\in R$,
\begin{equation}\label{lie:eq:jordanthree}
 \mu(f)\mu\in J,\qquad
 \mu(f)\mu(u)\mu\in J,\qquad f\mu^2(u)\mu\in J.
\end{equation}
The first assertion follows from $[\mu,f\mu]=\mu(f)\mu$. For the
second, expand
\[
 [\mu,f\mu(u)\mu]-[f\mu,\mu(u)\mu]
       =2\mu(f)\mu(u)\mu.
\]
The first bracket has its first entry in $J$; the second has its second
entry in $J$ by the first assertion. Subtracting
$\mu(f)\mu(u)\mu$ from $\mu(f\mu(u))\mu$ proves the third assertion.

Choose $f$ with $\mu(f)\ne0$. There exists $u$ with $\mu^2(u)\ne0$:
take $u=f$ if possible, and otherwise take $u=f^2$, since then
$\mu^2(f^2)=2\mu(f)^2$. Put $q=\mu^2(u)$.
Equation~\eqref{lie:eq:jordanthree} gives $Rq\mu\subset J$.
For $\tau\in L$ the two brackets are
\begin{align*}
 [q\mu,f\tau]&=q\mu(f)\tau+fq[\mu,\tau]-f\tau(q)\mu,\\
 [fq\mu,\tau]&=fq[\mu,\tau]-\tau(fq)\mu.
\end{align*}
Since $\tau(fq)=\tau(f)q+f\tau(q)$, subtraction gives
\begin{equation}\label{lie:eq:jordankey}
 [q\mu,f\tau]-[fq\mu,\tau]-\tau(f)q\mu=\mu(f)q\tau.
\end{equation}
Each left-hand term lies in $J$. Consequently,
\[
 I=\{r\in R:rL\subset J\}
\]
contains the nonzero element $\mu(f)q$. This set is an associative ideal:
if $r\in I$, then $(sr)\tau=r(s\tau)\in J$ for every $s\in R$.
It is also $L$-stable, because
\[
 \delta(r)\tau=[\delta,r\tau]-r[\delta,\tau]\in J
 \qquad(\delta,\tau\in L).
\]
Hence $I=R$ and $J=L$. Finally, $L$ is nonabelian, since
$[\mu,f\mu]=\mu(f)\mu\ne0$.
\end{proof}

For $n\ge2$, regard $R_{n-2}$ from \eqref{lie:eq:Rr} as a subring of
$\kk[t,y,z_1,\ldots,z_{n-2}]$ and define
\begin{equation}\label{lie:eq:wittsub}
 \ww_n=R_{n-2}E\oplus R_{n-2}T
           \oplus\bigoplus_{i=1}^{n-2}R_{n-2}\partial_{z_i}\subset W_n.
\end{equation}
By \eqref{lie:eq:free}, this is the restriction of $\Der(R_{n-2})$.
It is closed under brackets, either by this identification or by
\eqref{lie:eq:frametable} and
$[fD,uZ]=fu[D,Z]+fD(u)Z-uZ(f)D$.
Lemmas~\ref{lie:lem:difsimple} and \ref{lie:lem:jordan} prove that it is simple.
The elements $b^jE$, $j\ge0$, are linearly independent, so it is
infinite-dimensional.

All elements of $\ww_n$ preserve $R_{n-2}$, whereas
\begin{equation}\label{lie:eq:wproper}
 \partial_y(c)=t\notin R_{n-2}.
\end{equation}
The nonmembership follows from Lemma~\ref{lie:lem:missingjets} by setting
all $z_i$ equal to zero. Thus $\partial_y\notin\ww_n$ and
$\ww_n\subsetneq W_n$.

Here is an explicit approximation to the missing field. Put
\[
 g_N=3t_N^2+2t_N^3b,\qquad D_N=T-g_NE\in\ww_n.
\]
The identity
\begin{equation}\label{lie:eq:gdiff}
 g_N-g=(t_N-t)\bigl(3(t_N+t)+2y(t_N^2+t_Nt+t^2)\bigr)
\end{equation}
gives $D_N-\partial_y\in\mm^{2N+2}W_n$, where
$\mm=(t,y,z_1,\ldots,z_{n-2})$.
For $z=(z_1,\ldots,z_{n-2})$ and
$V=P\partial_t+Q\partial_y+\sum_i U_i\partial_{z_i}\in W_n$, put
\[
 V_N=P(t_N,b,z)E+Q(t_N,b,z)D_N
             +\sum_i U_i(t_N,b,z)\partial_{z_i}\in\ww_n.
\]
The difference is
\begin{align*}
 V_N-V
 &=\bigl(P(t_N,b,z)-P+Q(t_N,b,z)(g-g_N)\bigr)\partial_t\\
 &\quad+\bigl(Q(t_N,b,z)-Q\bigr)\partial_y
       +\sum_i\bigl(U_i(t_N,b,z)-U_i\bigr)\partial_{z_i}.
\end{align*}
Every coefficient lies in $\mm^{2N+1}$ by \eqref{lie:eq:jeterror} and
\eqref{lie:eq:gdiff}.
As $N$ is arbitrary, Lemma~\ref{lie:lem:topology} proves density.

\section{The Hamiltonian series}\label{lie:sec:hamiltonian}

The standard bracket $\po{u}{v}=u_tv_y-u_yv_t$ preserves $B$, since
\begin{equation}\label{lie:eq:poissontable}
 \po{a}{b}=a_t=h,\qquad
 \po{a}{c}=ht-t^2y=a,\qquad \po{c}{b}=c_t=b.
\end{equation}
The coordinates $e=b$, $f=-a$, and $h=2c-1$ put these relations in
$\mathfrak{sl}_2$ form:
\begin{equation}\label{lie:eq:sl2}
 \po{h}{e}=2e,\qquad \po{h}{f}=-2f,\qquad \po{e}{f}=h,\qquad
 h^2+4ef=1.
\end{equation}
The inverse formulas $a=-f$, $b=e$, $c=(h+1)/2$ identify $B$ with
$\kk[e,f,h]/(h^2+4ef-1)$.

\begin{lemma}\label{lie:lem:decomposition}
For $d\ge0$, let $B_{\le d}$ be the image of the polynomials of total
degree at most $d$ in $e,f,h$. For $k,j\ge0$ set
\[
 v_{k,j}=(\ad f)^j(e^k),\qquad
 V_k=\Span_\kk\{v_{k,j}:0\le j\le2k\},
\]
where $\ad$ refers to the Poisson bracket. Then $V_k$ is an irreducible
module for the three operators $\ad e,\ad f,\ad h$,
$\dim V_k=2k+1$, and
\begin{equation}\label{lie:eq:decomposition}
 B_{\le d}=\bigoplus_{k=0}^d V_k,\qquad
 B=\bigoplus_{k\ge0}V_k,\qquad V_0=\kk1.
\end{equation}
\end{lemma}
\begin{proof}
The relation $h^2=1-4ef$ is monic in $h$. Division by this relation
gives the basis $e^if^jh^\epsilon$ with $i,j\ge0$ and
$\epsilon\in\{0,1\}$; reduction does not increase total degree. Hence
\[
 \dim B_{\le d}
 =\frac{(d+1)(d+2)}2+\frac{d(d+1)}2=(d+1)^2.
\]
The three adjoint operators preserve this filtration. Write them as
$\mathcal E,\mathcal F,\mathcal H$, respectively. The Jacobi identity
and \eqref{lie:eq:sl2} give
\[
 [\mathcal H,\mathcal E]=2\mathcal E,\qquad
 [\mathcal H,\mathcal F]=-2\mathcal F,\qquad
 [\mathcal E,\mathcal F]=\mathcal H.
\]
Starting from $\mathcal H(e^k)=2ke^k$, the identity
$\mathcal H\mathcal Fv=\mathcal F\mathcal Hv-2\mathcal Fv$
gives the first formula in
\begin{equation}\label{lie:eq:sl2rec}
 \mathcal H v_{k,j}=(2k-2j)v_{k,j},\qquad
 \mathcal E v_{k,j}=j(2k-j+1)v_{k,j-1}\quad(j\ge1).
\end{equation}
For the second formula, $\mathcal E(e^k)=0$ and
$\mathcal E\mathcal F(e^k)=\mathcal H(e^k)=2ke^k$.
If it holds at $j$, then
$\mathcal E\mathcal Fv_{k,j}
=\mathcal F\mathcal Ev_{k,j}+\mathcal Hv_{k,j}$,
whose coefficient is
$j(2k-j+1)+2k-2j=(j+1)(2k-j)$.

Since $\mathcal F(e)=-h$, $\mathcal F(h)=2f$, and
$\mathcal F(f)=0$, for an indeterminate $\lambda$ and $k\ge1$ one has
\[
\begin{aligned}
 \partial_\lambda(e-\lambda h-\lambda^2f)^k
 &=k(e-\lambda h-\lambda^2f)^{k-1}(-h-2\lambda f)\\
 &=\mathcal F\bigl((e-\lambda h-\lambda^2f)^k\bigr).
\end{aligned}
\]
For $k=0$, both operators kill $1$. The value at $\lambda=0$ is
$e^k$. Comparing coefficients and expanding by the multinomial
formula therefore gives, for every $k,j\ge0$,
\begin{equation}\label{lie:eq:sl2coefficients}
 v_{k,j}
 =j!\!\!\sum_{\substack{\rho+2\sigma=j\\\rho,\sigma\ge0\\\rho+\sigma\le k}}
 \frac{(-1)^{\rho+\sigma}k!}
 {(k-\rho-\sigma)!\,\rho!\,\sigma!}
 e^{k-\rho-\sigma}h^\rho f^\sigma.
\end{equation}
For $j=2k$ the only summand has $\rho=0$, $\sigma=k$; for $j>2k$
the sum is empty. Thus
\begin{equation}\label{lie:eq:sl2endpoint}
 v_{k,2k}=(-1)^k(2k)!f^k\ne0,\qquad v_{k,2k+1}=0.
\end{equation}
All $v_{k,j}$ with $0\le j\le2k$ are nonzero, since a zero iterate
would force $v_{k,2k}=0$. Their distinct $\mathcal H$-weights make
them linearly independent. Equations~\eqref{lie:eq:sl2rec} and
\eqref{lie:eq:sl2endpoint} prove stability of $V_k$.
For a nonzero vector $\sum_{j=0}^{2k}a_jv_{k,j}$, choose $a_j\ne0$.
The operator
\[
 \prod_{\substack{0\le\ell\le2k\\\ell\ne j}}
 \frac{\mathcal H-(2k-2\ell)}{2(\ell-j)}
\]
projects it onto $a_jv_{k,j}$. Thus every nonzero stable subspace
contains a weight vector. Repeated application of $\mathcal E$, using
the nonzero coefficients in \eqref{lie:eq:sl2rec}, gives $v_{k,0}$;
application of $\mathcal F$ then gives every $v_{k,j}$. Hence $V_k$
is irreducible.

Set
\[
 \mathcal C=\mathcal H^2+2\mathcal E\mathcal F
                          +2\mathcal F\mathcal E.
\]
Its three commutators are
\begin{align*}
 [\mathcal E,\mathcal C]
 &=-2\mathcal E\mathcal H-2\mathcal H\mathcal E
   +2\mathcal E\mathcal H+2\mathcal H\mathcal E=0,\\
 [\mathcal F,\mathcal C]
 &=2\mathcal F\mathcal H+2\mathcal H\mathcal F
   -2\mathcal H\mathcal F-2\mathcal F\mathcal H=0,\\
 [\mathcal H,\mathcal C]
 &=2(2\mathcal E\mathcal F-2\mathcal E\mathcal F)
   +2(-2\mathcal F\mathcal E+2\mathcal F\mathcal E)=0.
\end{align*}
Its value on $e^k$ is $4k^2e^k+4ke^k=4k(k+1)e^k$. Since it
commutes with $\mathcal F$, it has the scalar $4k(k+1)$ on $V_k$.
These scalars are distinct, so the sum of $V_0,\ldots,V_d$ is direct.
Its dimension is $\sum_{k=0}^d(2k+1)=(d+1)^2$. Since it lies in
$B_{\le d}$, the dimension count proves \eqref{lie:eq:decomposition}.
\end{proof}

\begin{proposition}\label{lie:prop:baseHamiltonian}
The Lie algebra $B/\kk$ is simple.
\end{proposition}
\begin{proof}
Let $0\ne J\lhd B/\kk$. For a nonzero element of $J$ choose $d$ with
representative in $B_{\le d}$. Polynomial projection in $\mathcal C$
isolates a nonzero component in some $V_k$, $k\ge1$; the projection
onto $V_k$ in this finite sum is
\[
 \prod_{\substack{0\le j\le d\\j\ne k}}
 \frac{\mathcal C-4j(j+1)}{4k(k+1)-4j(j+1)}.
\]
The ideal is stable under these operators. Irreducibility and
\eqref{lie:eq:sl2rec} put the class of $e^k$ in $J$.

The identity
\begin{equation}\label{lie:eq:Hraise}
 \po{e^k}{eh}=-2ke^{k+1}
\end{equation}
puts $e^{k+1}\bmod\kk$ in $J$. Applying $\ad f$ twice and using
$h^2=1-4ef$ gives
\begin{align}
 A_k:=(\ad f)^2(e^{k+1})
  &=(k+1)k e^{k-1}h^2-2(k+1)e^kf \notag\\
  &=(k+1)e^{k-1}\bigl(k-(4k+2)ef\bigr),\label{lie:eq:HlowerA}\\
 C_k:=\po{e^k}{fh}
  &=k e^{k-1}h^2-2ke^kf
    =ke^{k-1}(1-6ef).\label{lie:eq:HlowerC}
\end{align}
Both classes lie in $J$. The $ef$ coefficients cancel because
$-6(k+1)(4k+2)+6(k+1)(4k+2)=0$, and the constant coefficient is
$6k(k+1)-(k+1)(4k+2)=2(k+1)(k-1)$. Hence
\begin{equation}\label{lie:eq:Hlower}
 6A_k-\frac{(k+1)(4k+2)}k C_k
       =2(k+1)(k-1)e^{k-1}.
\end{equation}
For $k>1$ the scalar is nonzero. Descent gives $e\bmod\kk\in J$.
For every $j\ge1$, $\po{e}{he^{j-1}}=-2e^j$ then gives
$e^j\bmod\kk\in J$. Applying $\ad f$ and
\eqref{lie:eq:decomposition} proves $J=B/\kk$.
The bracket $\po{h}{e}=2e$ shows nonabelianity.
\end{proof}

Let $B'=\Span_\kk\{\po{u}{v}:u,v\in B\}$ be the derived Lie algebra
of $B$.

\begin{lemma}\label{lie:lem:trace}
There is a linear functional $\tau:B\to\kk$ with
$\tau(1)=1$, $\tau(\po{B}{B})=0$, and
\begin{equation}\label{lie:eq:derived}
 B=\kk1\oplus B',\qquad B'\cong B/\kk,\qquad
 d\Omega_B^1=B'\omega.
\end{equation}
On the normal basis it is given by
\begin{equation}\label{lie:eq:trace}
 \tau(e^if^j)=
 \begin{cases}(i!)^2/(2i+1)!,&i=j,\\0,&i\ne j,\end{cases}
 \qquad
 \tau(e^if^jh)=0.
\end{equation}
\end{lemma}
\begin{proof}
For $i,j\ge0$, omit terms with zero coefficient. The first four
generator actions are
\begin{align*}
 \po{h}{e^if^j}&=2(i-j)e^if^j,&
 \po{h}{e^if^jh}&=2(i-j)e^if^jh,\\
 \po{e}{e^if^j}&=j e^if^{j-1}h,&
 \po{f}{e^if^j}&=-i e^{i-1}f^jh.
\end{align*}
The remaining two actions, reduced by $h^2=1-4ef$, are
\begin{align*}
 \po{e}{e^if^jh}
 &=j e^if^{j-1}h^2-2e^{i+1}f^j\\
 &=j e^if^{j-1}-(4j+2)e^{i+1}f^j,\\
 \po{f}{e^if^jh}
 &=-i e^{i-1}f^jh^2+2e^if^{j+1}\\
 &=-i e^{i-1}f^j+(4i+2)e^if^{j+1}.
\end{align*}
Let $c_j=(j!)^2/(2j+1)!$. For $j\ge1$,
\[
 \frac{c_j}{c_{j-1}}
 =\frac{j^2}{(2j)(2j+1)}
 =\frac{j}{2(2j+1)},\qquad
 jc_{j-1}=(4j+2)c_j.
\]
The first four displayed actions have trace zero: a term containing
$h$ has trace zero, and $2(i-j)$ vanishes when $i=j$. In the fifth
action, only $i=j-1$ can contribute, and its trace is
$jc_{j-1}-(4j+2)c_j=0$. In the sixth, only $j=i-1$ can contribute,
and its trace is $-ic_{i-1}+(4i+2)c_i=0$. Thus $\tau$ is invariant
under $\ad e,\ad f,\ad h$.

For a monomial $v=q_1\cdots q_r$, where $r\ge1$ and
$q_i\in\{e,f,h\}$, put $Q_i=\prod_{\ell\ne i}q_\ell$; empty
products are $1$. For any $w\in B$, invariance applied to $wQ_i$
and the Leibniz rule give
\begin{align*}
 \tau(\po{v}{w})
 &=\sum_i\tau\!\left(Q_i\po{q_i}{w}\right)\\
 &=-\sum_i\tau\!\left(w\po{q_i}{Q_i}\right)\\
 &=-\sum_{i\ne j}\tau\!\left(
      w\!\!\prod_{\ell\ne i,j}q_\ell\,\po{q_i}{q_j}\right)\\
 &=-\sum_{i<j}\tau\!\left(
      w\!\!\prod_{\ell\ne i,j}q_\ell
      \bigl(\po{q_i}{q_j}+\po{q_j}{q_i}\bigr)\right)=0.
\end{align*}
The bracket with a constant is zero, so linearity proves this for
every $v,w\in B$. Thus $B'\subset\ker\tau$ and $B'\cap\kk=0$.
For $k\ge1$, $e^k=(2k)^{-1}\po{h}{e^k}$ belongs to $B'$.
The derived algebra is an ideal by the Jacobi identity, so it contains
every $V_k$ with $k\ge1$. Equation~\eqref{lie:eq:decomposition} and
$\tau(1)=1$ therefore give $B'=\bigoplus_{k\ge1}V_k=\ker\tau$,
and the quotient map identifies $B'$ with $B/\kk$.

Every algebraic one-form is a sum of forms $u\,dv$. On the affine
chart,
\[
 d(u\,dv)=du\wedge dv=(u_tv_y-u_yv_t)\,dt\wedge dy
          =\po{u}{v}\omega.
\]
The free module of global forms injects into its restriction to this
chart, so the equality holds globally and proves the last assertion
of \eqref{lie:eq:derived}.
\end{proof}

For $m\ge1$ set
\begin{equation}\label{lie:eq:Pm}
\begin{gathered}
 P_m=B[u_2,v_2,\ldots,u_m,v_m],\\
 \po{u_i}{v_j}=\delta_{ij},\qquad
 \po{u_i}{u_j}=\po{v_i}{v_j}=0,
\end{gathered}
\end{equation}
where $\delta_{ij}$ is $1$ for $i=j$ and $0$ otherwise. Use the bracket
of \eqref{lie:eq:poissontable} on $B$ and set all mixed brackets with $B$
equal to zero. The associated polynomial Hamiltonian fields are taken
with respect to $dt\wedge dy+\sum_{i=2}^mdu_i\wedge dv_i$. Define
\[
 \hh_{2m}=\{X_F:F\in P_m\}\subset H_{2m}.
\]

\begin{proposition}\label{lie:prop:Hproduct}
For every $m\ge1$, $P_m/\kk$ is a simple Lie algebra.
\end{proposition}
\begin{proof}
For $m=1$ this is Proposition~\ref{lie:prop:baseHamiltonian}.
Suppose $m\ge2$ and $0\ne J\lhd P_m/\kk$.
If $J\cap(B/\kk)\ne0$, this intersection is an ideal of $B/\kk$,
so $B/\kk\subset J$. In this proof membership in $J$ is understood
modulo constants. For every polynomial $G$ in the additional variables,
\[
 \po{e}{fG}=hG,\qquad
 \po{e}{hG}=-2eG,\qquad
 \po{f}{hG}=2fG.
\]
Thus $eG,fG,hG$ all belong to $J$. Fix an added pair $u,v$.
Writing $G=\sum_{j\ge0}G_jv^j$ with $G_j$ independent of $v$, put
$Q=\sum_{j\ge0}G_jv^{j+1}/(j+1)$. Then $\po{u}{Q}=\partial_vQ=G$
and
\[
 \po{eu}{fQ}-huQ=efG,\qquad
 \po{hu}{hQ}=h^2G
\]
belong to $J$. The first entries $eu,hu$ lie in $J$, and $huQ$
already does. The identity $h^2+4ef=1$ gives $G\in J$.
In particular $u\in J$. The same finite integration formula makes
$\po{u}{-}=\partial_v$ surjective on $P_m$, and hence $J=P_m/\kk$.

Suppose now that $J\cap(B/\kk)=0$. Choose a nonzero class in $J$ of
least total degree $d$ in the added variables. One has $d>0$.
Bracketing with their linear Hamiltonians gives all partial derivatives
in those variables. If $d>1$, some derivative has nonzero positive
degree $d-1$, contrary to minimality. Hence $d=1$, and a representative
has the form
\[
 F=b_0+\sum_{j=1}^{2m-2}b_jw_j,\qquad b_j\in B,
\]
where $w_1,\ldots,w_{2m-2}$ list the added variables. Each derivative
$b_j$, $j>0$, has class in $J\cap(B/\kk)$, so every such $b_j$ is a
scalar. For $b\in B$, $\po{b}{F}=\po{b}{b_0}$ also has zero class.
Thus the class of $b_0$ is central in $B/\kk$. The center is an ideal,
and simplicity and nonabelianity force it to be zero. Subtracting the
constant $b_0$ leaves a nonzero scalar linear form $\ell$ in the added
variables, with $\ell\in J$.

Write $\po{\ell}{-}=\delta=\sum_j c_j\partial_{w_j}\ne0$. Choose
$i$ with $c_i\ne0$ and set
\[
 z=w_i/c_i,\qquad z_j=w_j-c_jz\quad(j\ne i).
\]
These are linear coordinates: their inverse is $w_i=c_iz$ and
$w_j=z_j+c_jz$. They satisfy $\delta z=1$, $\delta z_j=0$, and
$\delta|_B=0$. For
$F=\sum_{\nu\ge0}F_\nu z^\nu$ with
$F_\nu\in B[z_j:j\ne i]$,
\begin{equation}\label{lie:eq:linearprimitive}
 \delta\left(\sum_{\nu\ge0}
          \frac{F_\nu z^{\nu+1}}{\nu+1}\right)=F.
\end{equation}
Thus $\po{\ell}{-}$ is surjective on $P_m$, and $J=P_m/\kk$.
The bracket $\po{h}{e}=2e$ proves nonabelianity.
\end{proof}

The Hamiltonian map has kernel $\kk$, so the proposition proves
simplicity of $\hh_{2m}$. The independent classes of $b^j$, $j\ge1$,
prove infinite-dimensionality. Comparing coefficients in the added
variables gives $P_m\cap\kk[t,y]=B$. If $X_t=X_F$ for $F\in P_m$,
then $t-F$ is a scalar, contradicting $t\notin B$. Thus $\hh_{2m}$
is proper. Substituting $t_N,b,u_i,v_i$ into any polynomial Hamiltonian
gives a difference in $\mm^{2N+1}$; its Hamiltonian field differs by
an element of $\mm^{2N}W_{2m}$. This proves density for every $m$.

\section{The special series}\label{lie:sec:special}

Fix $n\ge2$ and put $r=n-2$. For
$D=AE+CT+\sum_iU_i\partial_{z_i}\in\Der(R_r)$, contraction with
$\Omega_r$ is given by
\begin{align*}
 \iota_D\Omega_r
 &=A\,db\wedge dz_1\wedge\cdots\wedge dz_r
   -C\,\eta\wedge dz_1\wedge\cdots\wedge dz_r\\
 &\quad+\sum_{i=1}^r(-1)^{i+1}U_i\,
   \omega\wedge dz_1\wedge\cdots\wedge\widehat{dz_i}
                    \wedge\cdots\wedge dz_r.
\end{align*}
Here a hat means that the indicated factor is omitted, and an empty
exterior product is $1$. The displayed
forms constitute a basis of $\Omega_{R_r}^{n-1}$, so contraction is an
isomorphism from $\Der(R_r)$ onto $\Omega_{R_r}^{n-1}$. Define
\begin{equation}\label{lie:eq:specialsub}
 \ssub_n=\{D\in\Der(R_r):
       \iota_D\Omega_r\in d\Omega_{R_r}^{n-2}\},
\end{equation}
and identify its elements with their restrictions to the affine chart.
They preserve $\Omega_r$, since $d^2=0$, and therefore lie in $S_n$.

The identity $[\Lie_U,\iota_V]=\iota_{[U,V]}$ is zero on functions;
on $df$ it reads
$U(V(f))-V(U(f))=[U,V](f)$. Both sides are graded derivations,
so it holds on all differential forms. If $U,V$ preserve $\Omega_r$,
then $d\iota_V\Omega_r=0$ and this identity gives
\begin{equation}\label{lie:eq:cartanexact}
 \iota_{[U,V]}\Omega_r
  =\Lie_U(\iota_V\Omega_r)
  =d(\iota_U\iota_V\Omega_r).
\end{equation}
Thus $\ssub_n$ is a Lie subalgebra. When $r=0$, its defining condition
is $\iota_D\omega\in dB$, so $\ssub_2=\hh_2$.

\subsection*{One added variable}
Suppose $r=1$ and write $z=z_1$. Extend each $v\in\Der(B)$ to $B[z]$
by $v(z)=0$, and put $\delta_v=\diver_\omega(v)$. Formula
\eqref{lie:eq:framediv} gives $\delta_{AE+CT}=E(A)+T(C)+6aC$.
For $k\ge0$ define
\begin{equation}\label{lie:eq:Tk}
 T_k(v)=z^kv-\frac{z^{k+1}}{k+1}\delta_v\partial_z.
\end{equation}
Every global divergence-free field on $B[z]$ has a unique finite
expression
\begin{equation}\label{lie:eq:S3full}
 q\partial_z+\sum_{k\ge0}T_k(v_k),
 \qquad q\in B,\quad v_k\in\Der(B).
\end{equation}
Indeed, write its horizontal part as $\sum_kz^kv_k$. The equation for
its vertical coefficient is
$\partial_zD(z)=-\sum_kz^k\delta_{v_k}$, whose polynomial solutions
are
$D(z)=q-\sum_kz^{k+1}\delta_{v_k}/(k+1)$.

Each $T_k(v)$ is exact. Since $d\iota_v\omega=\delta_v\omega$,
\begin{align}
 -d\left(\frac{z^{k+1}}{k+1}\iota_v\omega\right)
 &=-z^kdz\wedge\iota_v\omega
       -\frac{z^{k+1}}{k+1}\delta_v\omega\notag\\
 &=z^k\iota_v\omega\wedge dz
       -\frac{z^{k+1}}{k+1}\delta_v\omega
   =\iota_{T_k(v)}(\omega\wedge dz).
 \label{lie:eq:Tkprimitive}
\end{align}
Moreover, $\iota_{q\partial_z}(\omega\wedge dz)=q\omega$.
If $q\omega=d\lambda$ over $B$, the same $\lambda$ is a primitive
over $B[z]$. Conversely, pulling a primitive over $B[z]$ back along
$z=0$ gives a primitive over $B$. Lemma~\ref{lie:lem:trace} therefore yields
\begin{equation}\label{lie:eq:S3decomp}
 \ssub_3=B'\partial_z\ \oplus\
          \bigoplus_{k\ge0}T_k(\Der(B)).
\end{equation}
Thus $\partial_z\notin\ssub_3$, and $\ssub_3$ has codimension one
in the global divergence-free fields on $Q\times\A^1$.

For $q\in B$, the product rule for divergence gives
$\diver_\omega(qv)=q\delta_v+v(q)$. Hence
\begin{align}
 [q\partial_z,T_{k+1}(v)]
  &=(k+1)z^kqv-z^{k+1}\bigl(q\delta_v+v(q)\bigr)\partial_z
    \notag\\
  &=(k+1)T_k(qv)\qquad(k\ge0),\label{lie:eq:Tklower}\\
 [q\partial_z,T_0(v)]
  &=-\bigl(q\delta_v+v(q)\bigr)\partial_z
   =-\diver_\omega(qv)\partial_z.\label{lie:eq:Tkbottom}
\end{align}
The fields in $B\partial_z$ commute. Induction on $j$ using these
two formulas gives, for every $k,j\ge0$,
\begin{equation}\label{lie:eq:Tkiteration}
 (\ad(e\partial_z))^jT_k(v)=
 \begin{cases}
 \displaystyle\frac{k!}{(k-j)!}\,T_{k-j}(e^jv),&0\le j\le k,\\[5pt]
 -k!\,\diver_\omega(e^{k+1}v)\partial_z,&j=k+1,\\
 0,&j\ge k+2.
 \end{cases}
\end{equation}
For $j<k$, the next bracket multiplies the coefficient by $k-j$;
at $j=k$ equation~\eqref{lie:eq:Tkbottom} gives the second line, and
the next bracket is zero.

\begin{proposition}\label{lie:prop:S3}
The Lie algebra $\ssub_3$ is simple.
\end{proposition}
\begin{proof}
Let $0\ne J\lhd\ssub_3$. We first show $J\cap B'\partial_z\ne0$.
Choose a nonzero element of $J$ and write it as in
\eqref{lie:eq:S3decomp}. If every $v_k$ is zero, the assertion follows.
Otherwise, let $N$ be the largest index with $v_N\ne0$ and apply
$(\ad(e\partial_z))^N$. Since $e\in B'$, the result belongs to $J$.
Equation~\eqref{lie:eq:Tkiteration} shows that it has the form
$T_0(v)+q_0\partial_z$, where
\[
 v=N!e^Nv_N\in\Der(B),\qquad q_0\in B'.
\]
The vector field $v$ is nonzero because $B$ is a domain and $\Der(B)$
is free over $B$.

At least one $q\in\{e,f,h\}$ satisfies
$\diver_\omega(qv)\ne0$. Indeed, if all three divergences vanished,
the product rule would give
\[
 v(e)=-\delta_v e,\qquad v(f)=-\delta_v f,
 \qquad v(h)=-\delta_v h.
\]
Applying $v$ to $h^2+4ef=1$ would then yield
\[
 0=2h\,v(h)+4f\,v(e)+4e\,v(f)
   =-2\delta_v(h^2+4ef)=-2\delta_v.
\]
It would follow that $v$ vanishes on the generators $e,f,h$,
contrary to $v\ne0$. For the resulting $q$, the bracket
$[q\partial_z,T_0(v)+q_0\partial_z]$ is a nonzero element of
$J\cap B'\partial_z$ by \eqref{lie:eq:Tkbottom}. Its coefficient lies
in $B'$ because
$(\diver_\omega(qv))\omega=d(\iota_{qv}\omega)$.

The space $M=\{q\in B':q\partial_z\in J\}$ is therefore nonzero.
For $u\in B'$, the Hamiltonian field $X_u$ has zero divergence,
so $T_0(X_u)=X_u\in\ssub_3$. Since
\[
 [X_u,q\partial_z]=\po{u}{q}\partial_z,
\]
$M$ is a Lie ideal of $B'$. Lemma~\ref{lie:lem:trace} and
Proposition~\ref{lie:prop:baseHamiltonian} imply $M=B'$.
Equation~\eqref{lie:eq:Tklower} now gives
$T_k(qv)\in J$ for every $q\in B'$, $v\in\Der(B)$, and $k\ge0$.
Using $e,h\in B'$ and $h^2+4ef=1$, we obtain
\[
 T_k(v)=T_k\bigl(h(hv)\bigr)+4T_k\bigl(e(fv)\bigr)\in J.
\]
Together with $B'\partial_z\subset J$, this proves $J=\ssub_3$.
The bracket $[X_h,e\partial_z]=2e\partial_z$ proves nonabelianity.
\end{proof}

\subsection*{At least two added variables}
Suppose $r\ge2$, and let $\mathcal S_r$ denote the Lie algebra of
global $\Omega_r$-divergence-free fields on $R_r$.
For $v\in\Der(B)$, write $\delta_v=\diver_\omega(v)$.

\begin{proposition}\label{lie:prop:Shigher}
For every $r\ge2$, the algebra $\mathcal S_r$ is simple and equals
$\ssub_{r+2}$.
\end{proposition}
\begin{proof}
Let $0\ne J\lhd\mathcal S_r$. All $\partial_{z_i}$ belong to
$\mathcal S_r$. Express a nonzero field of $J$ in the free frame
$E,T,\partial_{z_i}$, and choose a nonzero coefficient monomial
$z^\alpha$ of maximal total $z$-degree. Apply $\partial_z^\alpha$
to its coefficients by successive brackets with $\partial_{z_i}$.
Every lower-degree monomial is killed. A different monomial of the
same degree has some exponent smaller than the corresponding
$\alpha_i$ and is also killed. The resulting field is nonzero and has
the form
\[
 D_0=v+\sum_i q_i\partial_{z_i},\qquad
 v\in\Der(B),\quad q_i\in B,\quad\delta_v=0.
\]
If $v\ne0$, choose $q\in B$ with $v(q)\ne0$. Since
$q\partial_{z_j}\in\mathcal S_r$,
\[
 [D_0,q\partial_{z_j}]=v(q)\partial_{z_j}\in J.
\]
If $v=0$, choose $q_i\ne0$ and $j\ne i$. The field
$z_i\partial_{z_j}$ belongs to $\mathcal S_r$, and
$[D_0,z_i\partial_{z_j}]=q_i\partial_{z_j}\in J$.
After renumbering the added coordinates, we have
$0\ne q\partial_{z_1}\in J$.

Set $M=\{q\in B:q\partial_{z_1}\in J\}$. For $q\in M$ and
$u\in B$, the following brackets use divergence-free fields:
\begin{equation}\label{lie:eq:shears}
 \begin{aligned}
 [q\partial_{z_1},z_1u\partial_{z_2}]&=qu\partial_{z_2},\\
 [z_2\partial_{z_1},qu\partial_{z_2}]&=-qu\partial_{z_1}.
 \end{aligned}
\end{equation}
Thus $M$ is an associative ideal of $B$. For any $v\in\Der(B)$,
extend $v$ trivially in the added variables and put
$\widetilde v=v-z_2\delta_v\partial_{z_2}$. Then
\[
 \diver_{\Omega_r}\widetilde v
  =\delta_v-\partial_{z_2}(z_2\delta_v)=0,
 \qquad
 [\widetilde v,q\partial_{z_1}]=v(q)\partial_{z_1}.
\]
Hence $M$ is stable under every derivation of $B$.
Lemma~\ref{lie:lem:difsimple} gives $M=B$, so $\partial_{z_1}\in J$.

For a polynomial $\sum_{j\ge0}a_jz_i^j$ with coefficients independent
of $z_i$, define
\begin{equation}\label{lie:eq:polynomialintegral}
 \mathcal I_i\left(\sum_{j\ge0}a_jz_i^j\right)
   =\sum_{j\ge0}\frac{a_jz_i^{j+1}}{j+1}.
\end{equation}
Given $D\in\mathcal S_r$, write
\[
 \begin{aligned}
 D&=AE+CT+\sum_{i=1}^rU_i\partial_{z_i},\\
 Y_0&=\mathcal I_1(A)E+\mathcal I_1(C)T
       +\sum_{i=1}^r\mathcal I_1(U_i)\partial_{z_i}.
 \end{aligned}
\]
Then $[\partial_{z_1},Y_0]=D$. Formula~\eqref{lie:eq:framediv} gives
\begin{align*}
 \diver_{\Omega_r}Y_0
 &=\mathcal I_1\left(E(A)+T(C)+6aC
                +\sum_{i=2}^r\partial_{z_i}U_i\right)+U_1\\
 &=-\mathcal I_1(\partial_{z_1}U_1)+U_1
   =U_1\big|_{z_1=0}.
\end{align*}
Put $Q=\mathcal I_2(U_1|_{z_1=0})$ and $Y=Y_0-Q\partial_{z_2}$.
The polynomial $Q$ is independent of $z_1$, and
\[
 \diver_{\Omega_r}Y
   =U_1|_{z_1=0}-\partial_{z_2}Q=0,
 \qquad [\partial_{z_1},Y]=D.
\]
It follows that $D\in J$, so $J=\mathcal S_r$.
The bracket
$[\partial_{z_1},z_1\partial_{z_2}]=\partial_{z_2}$
proves nonabelianity.

The same construction and \eqref{lie:eq:cartanexact} give
\[
 \iota_D\Omega_r
   =d\bigl(\iota_{\partial_{z_1}}\iota_Y\Omega_r\bigr).
\]
Thus every $D\in\mathcal S_r$ belongs to $\ssub_{r+2}$.
The defining exactness condition gives the reverse inclusion.
\end{proof}

\subsection*{Properness and density in every dimension}
Every field in $\ssub_n$ preserves $R_{n-2}$, whereas the ambient
divergence-free field $\partial_y$ does not, by \eqref{lie:eq:wproper}.
Hence $\ssub_n\subsetneq S_n$.

Take $D\in S_n$ on the affine chart and put
$\beta=\iota_D\Omega_0$, where
$\Omega_0=dt\wedge dy\wedge dz_1\wedge\cdots\wedge dz_r$.
Since $d\beta=0$, Lemma~\ref{lie:lem:poincare} supplies a polynomial
$(n-2)$-form $\gamma$ with $d\gamma=\beta$.
Define the algebra map
\[
 \psi_N^*:\kk[t,y,z_1,\ldots,z_r]\longrightarrow R_r,
 \qquad t\longmapsto t_N,
 \quad y\longmapsto b,
 \quad z_i\longmapsto z_i.
\]
Extend it to forms by $\psi_N^*(df)=d(\psi_N^*f)$ and
$\psi_N^*(\lambda\wedge\mu)=\psi_N^*\lambda\wedge\psi_N^*\mu$.
The Leibniz rule and $d^2=0$ show that this extension commutes with $d$.
Contraction determines a unique
global derivation $D_N$ satisfying
\begin{equation}\label{lie:eq:Spullback}
 \iota_{D_N}\Omega_r=d(\psi_N^*\gamma)=\psi_N^*\beta.
\end{equation}
Consequently $D_N\in\ssub_n$.

Write $z=(z_1,\ldots,z_r)$ and
$D=P\partial_t+Q\partial_y+\sum_iU_i\partial_{z_i}$.
Set $P_N=P(t_N,b,z)$, with $Q_N,U_{i,N}$ defined in the same way.
On the chart, $\Omega_r=\Omega_0$ and
$dt_N=(\partial_t t_N)dt+(\partial_y t_N)dy$. Substitution in the
contraction formula gives
\begin{equation}\label{lie:eq:Sfieldapprox}
 \begin{aligned}
 D_N&=(P_N-Q_N\partial_y t_N)\partial_t
       +Q_N(\partial_t t_N)\partial_y\\
    &\quad+\sum_iU_{i,N}(\partial_t t_N)\partial_{z_i}.
 \end{aligned}
\end{equation}
Each substituted coefficient differs from the original coefficient
by an element of $\mm^{2N+1}$, by \eqref{lie:eq:jeterror}.
Equation~\eqref{lie:eq:jetdiff} gives
$\partial_t t_N-1,\partial_y t_N\in\mm^{2N}$.
Subtracting $D$ from \eqref{lie:eq:Sfieldapprox}, its coefficients are
\[
 \begin{gathered}
 P_N-P-Q_N\partial_y t_N,\qquad
 Q_N-Q+Q_N(\partial_t t_N-1),\\
 U_{i,N}-U_i+U_{i,N}(\partial_t t_N-1).
 \end{gathered}
\]
They lie in $\mm^{2N}$, so
\begin{equation}\label{lie:eq:Sdensity}
 D_N-D\in\mm^{2N}W_n.
\end{equation}
Lemma~\ref{lie:lem:topology} proves density. For example, in dimension
three,
\[
 E(t_N)\partial_z
  =\bigl(1-(N+1)(-ty)^N\bigr)\partial_z\in\ssub_3,
 \qquad
 E(t_N)\omega=d(t_N\,db).
\]
The difference from $\partial_z$ lies in $\mm^{2N}W_3$.
The fields $X_{b^j}$ for $n=2$ and $j\ge1$,
$b^j\partial_z$ for $n=3$ and $j\ge1$, and
$b^j\partial_{z_1}$ for $n\ge4$ and $j\ge0$ give
linearly independent families in the respective algebras.

\section{The contact series}\label{lie:sec:contact}

For $m\ge1$ use coordinates
$(t,y,p,u_2,v_2,\ldots,u_m,v_m)$ and the standard contact form
\[
 \alpha_0=dt+p\,dy+\sum_{i=2}^m u_i\,dv_i.
\]
Thus $(p_1,q_1)=(p,y)$ and $(p_i,q_i)=(u_i,v_i)$ for $i\ge2$
in \eqref{lie:eq:contactX}. Set
\begin{equation}\label{lie:eq:Dm}
 s=p+g=p+3t^2+2t^3y,\qquad
 D_m=B[s,u_2,v_2,\ldots,u_m,v_m]
       \subset\kk[t,y,p,u_2,v_2,\ldots,u_m,v_m].
\end{equation}
The element $s$ is algebraically independent over $B$, since it is
monic of degree one in the independent variable $p$. Define
\begin{equation}\label{lie:eq:contactsub}
 \kc_{2m+1}=\{Y_F:F\in D_m\}.
\end{equation}

\subsection*{The contact bracket}
The Reeb derivation is $R=\partial_t$, with $p,y,u_i,v_i$ held fixed:
$\alpha_0(R)=1$ and $\iota_Rd\alpha_0=0$. Its values are
\begin{equation}\label{lie:eq:Reebtable}
 Ra=h,\quad Rb=0,\quad Rc=b,\quad Rs=6a,\quad
 Ru_i=Rv_i=0.
\end{equation}
Thus $R$ preserves $D_m$. Each element is an ambient polynomial of
finite $t$-degree, so it is killed by a sufficiently high power of $R$.
For $U,V\in B$, \eqref{lie:eq:contactX} gives
\begin{equation}\label{lie:eq:contactbase}
 \jb{U}{V}=U E(V)-V E(U),\qquad
 \jb{U}{s}=6aU-T(U).
\end{equation}
For the second formula, $Y_U(p)=pE(U)-\partial_yU$ and
$Y_U(g)=6aU$. Subtracting $sE(U)=(p+g)E(U)$ leaves
$6aU-\partial_yU-gE(U)$. The six brackets of the base generators are
\begin{equation}\label{lie:eq:contacttable}
\begin{aligned}
 \jb{a}{b}&=aE(b)-bE(a)=-bh,\\
 \jb{a}{c}&=ab-ch=c(c-1)-c(2c-1)=-c^2,\\
 \jb{a}{s}&=6a^2-T(a)=6a^2-4a^2=2a^2,\\
 \jb{b}{c}&=bE(c)-cE(b)=b^2,\\
 \jb{b}{s}&=6ab-T(b)=6ab-1,\\
 \jb{c}{s}&=6ac-T(c)=6ac-ah=a(4c+1).
\end{aligned}
\end{equation}
For $F\in B[s]$ and $2\le i,j\le m$, the added generators satisfy
\begin{equation}\label{lie:eq:contactmixed}
 \jb{u_i}{v_j}=\delta_{ij},\quad
 \jb{u_i}{u_j}=\jb{v_i}{v_j}=0,\quad
 \jb{F}{u_i}=0,\quad
 \jb{F}{v_i}=-v_iRF .
\end{equation}
Indeed, $Y_{u_i}=\partial_{v_i}$ and
$Y_{v_i}=v_i\partial_t-\partial_{u_i}$; also
$Y_F(u_i)=u_iRF$ and $Y_F(v_i)=0$.

For arbitrary polynomial functions $F,G$, formula~\eqref{lie:eq:contactX}
gives
\begin{equation}\label{lie:eq:contactproduct}
 Y_1=R,\qquad \jb{1}{F}=RF,\qquad
 Y_{FG}=FY_G+GY_F-FG\,R.
\end{equation}
For the last identity, the $\partial_t$ coefficient is
\[
\begin{aligned}
 FG-\sum_i p_i(F_{p_i}G+FG_{p_i})
 &=F\left(G-\sum_i p_iG_{p_i}\right)\\
 &\quad+G\left(F-\sum_i p_iF_{p_i}\right)-FG.
\end{aligned}
\]
The $\partial_{q_i}$ coefficient is
$(FG)_{p_i}=FG_{p_i}+GF_{p_i}$, and the $\partial_{p_i}$ coefficient is
\[
 p_i(FG)_t-(FG)_{q_i}
 =F(p_iG_t-G_{q_i})+G(p_iF_t-F_{q_i}).
\]
Consequently,
\begin{align}
 \jb{F}{GH}
 &=G\,Y_F(H)+H\,Y_F(G)-GH\,RF\notag\\
 &=G\jb{F}{H}+H\jb{F}{G}+GH\,RF,
       \label{lie:eq:JacobiLeibniz1}\\
 \jb{FG}{H}
 &=F\,Y_G(H)+G\,Y_F(H)-FG\,RH-HR(FG)\notag\\
 &=F\jb{G}{H}+G\jb{F}{H}-FG\,RH.
       \label{lie:eq:JacobiLeibniz2}
\end{align}
Equations~\eqref{lie:eq:Reebtable}--\eqref{lie:eq:contactmixed},
\eqref{lie:eq:contactproduct}, and these multiplication rules prove by
induction on products of generators that $D_m$ is closed under the
contact bracket. Thus \eqref{lie:eq:contactsub} is a Lie subalgebra,
identified with $(D_m,\jb{-}{-})$ by $F\mapsto Y_F$.

On $Q\times\A_s^1\times\A^{2m-2}$, the global form
\[
 \alpha=\eta+s\,db+\sum_{i=2}^m u_i\,dv_i
\]
restricts to $\alpha_0$ by \eqref{lie:eq:etaomega}. Its exterior derivative
is
\[
 d\alpha=(ds-6a\eta)\wedge db+\sum_{i=2}^mdu_i\wedge dv_i.
\]
Terms with a repeated $db$, $dv_i$, or $\eta$ vanish in the top
exterior power. The global coframe gives the nowhere-vanishing top form
\begin{align*}
 \alpha\wedge(d\alpha)^m
 &=m!\,\eta\wedge ds\wedge db\wedge
                \bigwedge_{i=2}^m(du_i\wedge dv_i)\\
 &=-m!\,\omega\wedge ds\wedge
                \bigwedge_{i=2}^m(du_i\wedge dv_i).
\end{align*}

\subsection*{Simplicity}
The function
\begin{equation}\label{lie:eq:slice}
 r=ah-bs=t-py\in D_m
 \quad\text{satisfies}\quad Rr=h^2+2ab-6ab=1.
\end{equation}

\begin{proposition}\label{lie:prop:contactsimple}
The Lie algebra $(D_m,\jb{-}{-})$ is simple for every $m\ge1$.
\end{proposition}
\begin{proof}
Let $0\ne J\lhd D_m$, choose $0\ne F\in J$, and let
$d=\deg_tF$ in the ambient polynomial ring. Since
$\jb{1}{F}=RF=\partial_tF$, the element $(\ad1)^dF\in J$
is nonzero and independent of $t$. On such elements,
\[
 \ad b=b\partial_t-\partial_p=-\partial_p,\qquad
 \ad u_i=\partial_{v_i},\qquad
 \ad v_i=v_i\partial_t-\partial_{u_i}=-\partial_{u_i}.
\]
Successively differentiate to the highest current degree in each of
$p,u_i,v_i$. Each step is a bracket with an element of $D_m$,
preserves independence of $t$, and leaves a nonzero result. This gives
a nonzero polynomial $P(b)\in J$.

Formula~\eqref{lie:eq:contactX} applied to $r=t-py$ gives
$Y_r(b)=-b$ and $Rr=1$, hence
\begin{equation}\label{lie:eq:contactweight}
 \jb{r}{P(b)}=-bP'(b)-P(b).
\end{equation}
Write $P(b)=\sum_{j\in S}P_jb^j$, where $S$ is its finite set of
nonzero coefficient indices, and choose $k\in S$. The eigenvalues
of $\ad r$ on $b^j$ are $-(j+1)$. Therefore the operator
\[
 \prod_{j\in S\setminus\{k\}}
 \frac{\ad r+(j+1)}{j-k}
\]
sends $P$ to $P_kb^k$, so $b^k\in J$.

For $k>0$, $Y_s(b)=1$ and $Rs=6a$ give
\begin{equation}\label{lie:eq:contactU}
 U_k=\jb{s}{b^k}=kb^{k-1}-6ab^k\in J.
\end{equation}
For $F\in B$, \eqref{lie:eq:contactbase} gives
$\jb{a}{F}=aE(F)-hF$. Thus
\[
 \jb{a}{b^{k-1}}=-hb^{k-1},\qquad
 \jb{a}{ab^k}=a(hb^k)-hab^k=0,
\]
and $\jb{a}{U_k}=-khb^{k-1}\in J$. Consequently
$hb^{k-1}\in J$, and
\begin{align}
 V_k:=\jb{a}{hb^{k-1}}
   &=2ab^k-h^2b^{k-1}\notag\\
   &=-b^{k-1}-2ab^k\in J.\label{lie:eq:contactV}
\end{align}
The combination
\begin{equation}\label{lie:eq:contactlower}
\begin{aligned}
 U_k-3V_k
 &=kb^{k-1}-6ab^k+3b^{k-1}+6ab^k\\
 &=(k+3)b^{k-1}
\end{aligned}
\end{equation}
lowers the exponent. Since $k+3\ne0$, descent gives $1\in J$.

For $F\in D_m$, choose $M\ge0$ with $R^{M+1}F=0$ and put
\begin{equation}\label{lie:eq:Reebintegral}
 I(F)=\sum_{j=0}^M
       \frac{(-1)^jr^{j+1}R^jF}{(j+1)!}\in D_m.
\end{equation}
Using $Rr=1$ and the Leibniz rule gives
\begin{align*}
 R I(F)
 &=\sum_{j=0}^M\frac{(-1)^jr^jR^jF}{j!}
   +\sum_{j=0}^M\frac{(-1)^jr^{j+1}R^{j+1}F}{(j+1)!}\\
 &=F+\sum_{j=1}^M
       \frac{((-1)^j+(-1)^{j-1})r^jR^jF}{j!}
       +\frac{(-1)^Mr^{M+1}R^{M+1}F}{(M+1)!}=F.
\end{align*}
Hence $F=\jb{1}{I(F)}\in J$ and $J=D_m$.
The bracket $\jb{1}{r}=1$ proves nonabelianity.
\end{proof}

\subsection*{Properness and density}
The equality $s=p+g$ is triangular and monic in $p$. A nonzero
coefficient of highest $s$-degree remains the nonzero coefficient of
the same $p$-degree. Thus an element of $D_m$ independent of $p$
has $s$-degree zero. Comparing coefficients of the independent
$u_i,v_i$ then gives
\begin{equation}\label{lie:eq:Dintersection}
 D_m\cap\kk[t,y]=B.
\end{equation}
In particular $t\notin D_m$. Since $F\mapsto Y_F$ is injective,
$Y_t\notin\kc_{2m+1}$, proving properness.

Set
\[
 p_N=s-3t_N^2-2t_N^3b\in D_m.
\]
Equations~\eqref{lie:eq:jet} and \eqref{lie:eq:gdiff} give
$t_N-t\in\mm^{2N+1}$ and $p_N-p\in\mm^{2N+2}$.
For any polynomial contact Hamiltonian $F$, substituting
$t_N,b,p_N,u_i,v_i$ for its coordinates gives $F_N\in D_m$ with
$F_N-F\in\mm^{2N+1}$. Formula~\eqref{lie:eq:contactX} then gives
$Y_{F_N}-Y_F\in\mm^{2N}W_{2m+1}$, proving density in the natural
filtration. The independent functions $b^j$, $j\ge0$, and injectivity
of the Hamiltonian correspondence prove infinite-dimensionality.

The four constructions prove Theorem~\ref{lie:thm:main}.

\section{Simplicity of the ambient algebras}\label{lie:sec:ambient}

The polynomial Cartan algebras in Theorem~\ref{lie:thm:main} are simple.
For $W_n$, let $I$ be a nonzero associative ideal of $A_n$ stable under
all derivations. Choose $P=\sum_\beta c_\beta x^\beta\in I$ and
a nonzero coefficient $c_\alpha$ of maximal total degree. Then
\[
 \partial^\alpha P=\alpha!c_\alpha\ne0.
\]
Indeed, every other exponent $\beta$ of degree at most $|\alpha|$
has $\beta_i<\alpha_i$ for some $i$, so its monomial is killed.
Thus $I=A_n$, and Lemma~\ref{lie:lem:jordan} proves simplicity of $W_n$.

For $S_n$, $n\ge2$, let $I$ be a nonzero Lie ideal and choose
$0\ne D=\sum_{i,\beta}c_{i,\beta}x^\beta\partial_{x_i}\in I$.
Choose $\alpha$ of maximal total degree among its nonzero coefficients.
Brackets with the constant fields $\partial_{x_i}$ give
\[
 \prod_{j=1}^n(\ad\partial_{x_j})^{\alpha_j}D
   =\alpha!\sum_i c_{i,\alpha}\partial_{x_i}\ne0.
\]
Hence $I$ contains a nonzero constant field
$v=\sum_i c_i\partial_{x_i}$. Choose $i$ with $c_i\ne0$.
For every $j\ne i$, the field $x_i\partial_{x_j}$ belongs to $S_n$,
and
\[
 [v,x_i\partial_{x_j}]=c_i\partial_{x_j}.
\]
Using any such $j$ also gives
$[\partial_{x_j},x_j\partial_{x_i}]=\partial_{x_i}$.
Thus every constant field belongs to $I$.

For $i<j$, put
\[
 D_{ij}(F)=F_{x_j}\partial_{x_i}-F_{x_i}\partial_{x_j},
 \qquad
 \theta_{ij}=\iota_{\partial_{x_j}}\iota_{\partial_{x_i}}\Omega_0.
\]
The constant forms $\theta_{ij}$ form a basis of the polynomial
$(n-2)$-forms. Their signs satisfy, for every $k$,
\[
 dx_k\wedge\theta_{ij}
  =\delta_{kj}\iota_{\partial_{x_i}}\Omega_0
   -\delta_{ki}\iota_{\partial_{x_j}}\Omega_0.
\]
Consequently,
\begin{align*}
 d(F\theta_{ij})
 &=\sum_kF_{x_k}\,dx_k\wedge\theta_{ij}\\
 &=F_{x_j}\iota_{\partial_{x_i}}\Omega_0
   -F_{x_i}\iota_{\partial_{x_j}}\Omega_0
  =\iota_{D_{ij}(F)}\Omega_0.
\end{align*}
For any $D\in S_n$, apply Lemma~\ref{lie:lem:poincare} to
$\iota_D\Omega_0$ and write its primitive as
$\sum_{i<j}F_{ij}\theta_{ij}$. The displayed identity and injectivity
of contraction give $D=\sum_{i<j}D_{ij}(F_{ij})$.

Fix an index $r$. If $F=\sum_{\ell\ge0}F_\ell x_r^\ell$ with
$\partial_{x_r}F_\ell=0$, set
$G=\sum_{\ell\ge0}F_\ell x_r^{\ell+1}/(\ell+1)$.
Then $\partial_{x_r}G=F$ and
\[
 [\partial_{x_r},D_{ij}(G)]
  =D_{ij}(\partial_{x_r}G)=D_{ij}(F)\in I.
\]
It follows that $I=S_n$. The bracket
$[\partial_{x_1},x_1\partial_{x_2}]=\partial_{x_2}$
proves nonabelianity.

For $H_{2m}=A_{2m}/\kk$, let $I$ be a nonzero Lie ideal and choose
a representative $F$ of degree $d\ge1$ of a nonzero class in $I$.
Brackets with the linear Hamiltonians give all coordinate partial
derivatives. Choose a monomial $c_\alpha x^\alpha$ of degree $d$
with $c_\alpha\ne0$, and choose $j$ with $\alpha_j>0$.
Writing $\varepsilon_j$ for the $j$th unit multi-index, the polynomial
$\partial^{\alpha-\varepsilon_j}F$ has degree at most one, and its
$x_j$-coefficient is $c_\alpha\alpha!\ne0$.
Thus $I$ contains the class of a nonzero linear Hamiltonian $\ell$.
Its Hamiltonian derivation is a nonzero constant-coefficient derivative.
The linear coordinates and polynomial antiderivative constructed in
Proposition~\ref{lie:prop:Hproduct} show that this derivative is surjective
on $A_{2m}$. Hence $I=A_{2m}/\kk$.
The bracket $\po{q_1^2}{p_1}=2q_1$ proves nonabelianity.

For the contact bracket on the full polynomial ring,
\[
 \jb{1}{F}=\partial_tF,\qquad
 \jb{p_i}{F}=\partial_{q_i}F,\qquad
 \jb{q_i}{F}=q_i\partial_tF-\partial_{p_i}F.
\]
Given a nonzero element $F$ of a Lie ideal, set $d=\deg_tF$.
Then $(\ad1)^dF$ is nonzero and independent of $t$.
On such polynomials, $\ad p_i=\partial_{q_i}$ and
$\ad q_i=-\partial_{p_i}$. Successively differentiating to the
highest current degree in each $q_i,p_i$ gives a nonzero constant.
After scalar multiplication, the ideal therefore contains $1$.
For $F=\sum_{j\ge0}F_jt^j$, with the $F_j$ independent of $t$,
\[
 \jb{1}{\sum_{j\ge0}\frac{F_jt^{j+1}}{j+1}}=F.
\]
The ideal is the whole algebra. Finally, $\jb{1}{t}=1$ proves
nonabelianity and hence simplicity of $K_{2m+1}$.

\section{Keller maps and related examples}\label{lie:sec:keller}

A Keller map is a polynomial map with constant nonzero Jacobian
determinant. The map recorded in \cite[Eq.~(2)]{Sha26} is
\begin{equation}\label{lie:eq:Kellermap}
\begin{aligned}
 F_1(x,y,z)&=(1+xy)^3z+y^2(1+xy)(4+3xy),\\
 F_2(x,y,z)&=y+3x(1+xy)^2z+3xy^2(4+3xy),\\
 F_3(x,y,z)&=2x-3x^2y-x^3z.
\end{aligned}
\end{equation}
Here and below $J_F$ denotes the matrix of partial derivatives of the
components of $F$.
On $x\ne0$, use the coordinates
\[
 \xi=1+xy,\qquad \zeta=2-3xy-x^2z.
\]
The identities $xy=\xi-1$ and $x^2z=5-3\xi-\zeta$ give
\begin{align*}
 x^2F_1
 &=(5-3\xi-\zeta)\xi^3+(\xi-1)^2\xi(3\xi+1)
   =\xi(\xi+1)-\xi^3\zeta,\\
 xF_2
 &=\xi-1+3\xi^2(5-3\xi-\zeta)+3(\xi-1)^2(3\xi+1)
   =4\xi+2-3\xi^2\zeta,\\
 F_3&=x\zeta.
\end{align*}
Put $P=\xi(\xi+1)-\xi^3\zeta$ and
$Q=4\xi+2-3\xi^2\zeta$. The coordinate Jacobian is
\[
 \det\frac{\partial(x,\xi,\zeta)}{\partial(x,y,z)}
 =\det\begin{pmatrix}
 1&0&0\\ y&x&0\\ -3y-2xz&-3x&-x^2
 \end{pmatrix}=-x^3,
\]
whereas
\[
 \det\frac{\partial(P/x^2,Q/x,x\zeta)}{\partial(x,\xi,\zeta)}
 =x^{-3}\det\begin{pmatrix}
 -2P&P_\xi&P_\zeta\\
 -Q&Q_\xi&Q_\zeta\\
 \zeta&0&1
 \end{pmatrix}.
\]
Expanding the latter determinant gives
$P_\xi(Q+\zeta Q_\zeta)-Q_\xi(2P+\zeta P_\zeta)$. Since
\[
 \begin{gathered}
 P_\xi=2\xi+1-3\xi^2\zeta,\quad P_\zeta=-\xi^3,\quad
 Q_\xi=4-6\xi\zeta,\quad Q_\zeta=-3\xi^2,\\
 Q+\zeta Q_\zeta=2P_\xi,\qquad
 2P+\zeta P_\zeta=2\xi^2+2\xi-3\xi^3\zeta,
 \end{gathered}
\]
this determinant is
\begin{align*}
 &2(2\xi+1-3\xi^2\zeta)^2
       -(4-6\xi\zeta)(2\xi^2+2\xi-3\xi^3\zeta)\\
 &\quad=8\xi^2+8\xi+2-24\xi^3\zeta-12\xi^2\zeta
                         +18\xi^4\zeta^2\\
 &\qquad\quad-\bigl(8\xi^2+8\xi-24\xi^3\zeta-12\xi^2\zeta
                         +18\xi^4\zeta^2\bigr)=2.
\end{align*}
The chain rule therefore gives $\det J_F=-2$ on $x\ne0$, and hence
everywhere, since the determinant is a polynomial.

Set $P_0=(0,0,-1/4)$ and
$P_\varepsilon=(\varepsilon,-3\varepsilon/2,13/2)$ for
$\varepsilon\in\{1,-1\}$. Substitution gives
$F(P_0)=(-1/4,0,0)$. At $P_\varepsilon$, one has
$xy=-3/2$, and the three components are
\begin{equation}\label{lie:eq:Kellercollision}
\begin{aligned}
 F_1(P_\varepsilon)&=-13/16+9/16=-1/4,\\
 F_2(P_\varepsilon)&=\varepsilon(-3/2+39/8-27/8)=0,\\
 F_3(P_\varepsilon)&=\varepsilon(2+9/2-13/2)=0.
\end{aligned}
\end{equation}
Thus $F(P_0)=F(P_1)=F(P_{-1})$, while $x$ takes the values $0,1,-1$.

\begin{proposition}\label{lie:prop:kellerexamples}
The map \eqref{lie:eq:Kellermap}, its products with identity maps, and its
cotangent and contact lifts give proper dense simple subalgebras of
\[
 W_n,\ S_n\quad(n\ge3),\qquad
 H_{2m},\ K_{2m+1}\quad(m\ge3).
\]
Each subalgebra is isomorphic to its ambient algebra.
\end{proposition}
\begin{proof}
For $n\ge3$, write $\mathbf x=(x,y,z,x_4,\ldots,x_n)$ and extend $F$
by the components $x_4,\ldots,x_n$. Then $F(0)=0$ and $\det J_F=-2$.
Let $\mathbf u=(u_1,\ldots,u_n)$ be independent target coordinates,
and put $R_F=\kk[F_1,\ldots,F_n]\subset\kk[\mathbf x]$.
The components are algebraically independent. Indeed, a nonzero
relation $A(F)=0$ of minimal degree would give
\[
 \bigl(A_{u_1}(F),\ldots,A_{u_n}(F)\bigr)J_F=0
\]
by differentiation. Invertibility of $J_F$ makes every entry zero.
Some derivative of the nonconstant polynomial $A$ is nonzero in
characteristic zero, producing a relation of smaller degree.

Let $\mathbf x_j$ denote the $j$th coordinate in the displayed tuple.
The inverse matrix $J_F^{-1}$ is polynomial, by the adjugate formula.
Define
\begin{equation}\label{lie:eq:Kellerdual}
 \delta_i=\sum_j(J_F^{-1})_{ji}\partial_{\mathbf x_j},
 \qquad \delta_i(F_j)=\delta_{ij}.
\end{equation}
These fields form a basis of $W_n$ over $\kk[\mathbf x]$.
The commutator $[\delta_i,\delta_j]$ annihilates every $F_k$;
multiplication of its coefficient vector by $J_F$ is therefore zero,
so $[\delta_i,\delta_j]=0$.
For polynomials $A_i,B_i$ in $\mathbf u$,
\[
 \left[\sum_i A_i(F)\delta_i,\sum_jB_j(F)\delta_j\right]
 =\sum_j\left(\sum_i
       (A_i\partial_{u_i}B_j-B_i\partial_{u_i}A_j)\right)(F)\delta_j.
\]
Consequently the map
\[
 \Phi:\sum_i A_i(\mathbf u)\partial_{u_i}
          \longmapsto\sum_i A_i(F)\delta_i
\]
is an injective Lie homomorphism, with image
$\bigoplus_i R_F\delta_i$. The points in \eqref{lie:eq:Kellercollision},
with all added coordinates zero, show $x\notin R_F$. Thus
$x\delta_1$ is absent from the image, which is proper.

The substitution $\mathbf u=F(\mathbf x)$ has a formal inverse at zero.
Set
$H_1(\mathbf u)=J_F(0)^{-1}\mathbf u$. If
$F(H_{d-1})-\mathbf u$ vanishes through degree $d-1$, let $E_d$ be
its homogeneous part of degree $d$ and set
\[
 H_d=H_{d-1}-J_F(0)^{-1}E_d\qquad(d\ge2).
\]
The added term changes the linear part of $F$ by $-E_d$ and its
higher-degree parts only in degrees at least $d+1$. Thus
$F(H_d)-\mathbf u$ vanishes through degree $d$.
The limit $H$ satisfies $F(H(\mathbf u))=\mathbf u$.
If two formal tuples with zero constant term first differ in degree
$d\ge1$, their images under
$F$ first differ by $J_F(0)$ times that degree-$d$ difference.
It follows that $H(F(\mathbf x))=\mathbf x$.
For a polynomial $A(\mathbf x)$, truncate $A(H(\mathbf u))$ below
degree $N$ to a polynomial $A_N$. Then
\[
 A_N(F(\mathbf x))-A(\mathbf x)\in\mm^N.
\]
Expressing any vector field in the basis \eqref{lie:eq:Kellerdual} and
applying this approximation to its coefficients proves density of
$\Phi(W_n)$.

For the special series, put
$\Omega_{\mathbf x}=d\mathbf x_1\wedge\cdots\wedge d\mathbf x_n$ and
$\Omega_{\mathbf u}=du_1\wedge\cdots\wedge du_n$. Then
$F^*\Omega_{\mathbf u}=-2\Omega_{\mathbf x}$.
Applying $\Lie_{\delta_i}$ to the left side differentiates each
$dF_j$ to $d(\delta_iF_j)=0$. Thus every $\delta_i$ has zero
divergence, and \eqref{lie:eq:divproduct} gives
\[
 \diver_{\Omega_{\mathbf x}}\!\left(\sum_i A_i(F)\delta_i\right)
       =\left(\sum_i\partial_{u_i}A_i\right)(F).
\]
Hence $\Phi$ restricts to an embedding of $S_n$ into itself.
The coefficient of $\delta_1$ in $\partial_z$ is
$\partial_zF_1=(1+xy)^3$. Its values at $P_0$ and $P_1$ are
$1$ and $-1/8$, so it does not lie in $R_F$. Therefore
$\partial_z\notin\Phi(S_n)$.

For $D\in S_n$, its coefficients in formal $\mathbf u$ coordinates
are $\widehat A_i(\mathbf u)=D(F_i)(H(\mathbf u))$.
The preceding divergence formula, applied to formal series, gives
$\sum_i\partial_{u_i}\widehat A_i=0$.
Writing $\widehat A_i=\sum_{d\ge0}A_{i,d}$ in homogeneous parts gives
$\sum_i\partial_{u_i}A_{i,d}=0$ for each $d$, because the resulting
degrees $d-1$ are distinct. Truncating all coefficients below degree
$N$ produces a polynomial field in $S_n$ whose image differs from
$D$ by an element of $\mm^NW_n$. This proves density.

For the Hamiltonian series, use $n=m$ and introduce
$\mathbf p=(p_1,\ldots,p_m)^T$. The polynomial map
\begin{equation}\label{lie:eq:Kellercotangent}
 G(\mathbf x,\mathbf p)
   =\bigl(F(\mathbf x),J_F(\mathbf x)^{-T}\mathbf p\bigr)
   =(\mathbf u,\mathbf v)
\end{equation}
has block-triangular Jacobian with determinant
$\det J_F\det J_F^{-T}=1$. For
$\lambda_{\mathbf x}=\sum_i p_i\,d\mathbf x_i$ and
$\lambda_{\mathbf u}=\sum_i v_i\,du_i$,
\[
 G^*\lambda_{\mathbf u}
   =(J_F^{-T}\mathbf p)^TJ_F\,d\mathbf x
   =\mathbf p^T\,d\mathbf x=\lambda_{\mathbf x}.
\]
Taking $-d$ shows that $G$ preserves the standard symplectic forms.
For $\mathbb J=\begin{pmatrix}0&I_m\\-I_m&0\end{pmatrix}$, with
$I_m$ the identity matrix, this is
$J_G^T\mathbb J J_G=\mathbb J$, equivalently
$J_G\mathbb J J_G^T=\mathbb J$. For $f,g\in\kk[\mathbf u,\mathbf v]$,
write $\nabla$ for the column gradient. The chain rule gives
\[
 \po{f\circ G}{g\circ G}
   =(\nabla f\circ G)^TJ_G\mathbb J J_G^T(\nabla g\circ G)
   =\po{f}{g}\circ G.
\]
The same minimal-degree argument proves algebraic independence of
the components of $G$. Composition therefore embeds the polynomial
Poisson algebra, and modulo constants gives an embedding of $H_{2m}$.
The collision points with $\mathbf p=0$ have the same image under
$G$, while $x$ separates them. Hence $x-f\circ G$ cannot be constant,
and $X_x$ is absent from the image.
Since $G(0)=0$ and $J_G(0)$ is invertible, the formal construction
above approximates every Hamiltonian function to any prescribed
order. An error in $\mm^{N+1}$ gives a Hamiltonian-field error in
$\mm^NW_{2m}$, proving density.

For the contact series, add a coordinate $t$ and set
$C(t,\mathbf x,\mathbf p)=(t,G(\mathbf x,\mathbf p))$.
The forms
$\alpha_{\mathbf x}=dt+\lambda_{\mathbf x}$ and
$\alpha_{\mathbf u}=dt+\lambda_{\mathbf u}$ satisfy
$C^*\alpha_{\mathbf u}=\alpha_{\mathbf x}$, and $J_C^{-1}$ is
polynomial. For target polynomials $f,g\in\kk[t,\mathbf u,\mathbf v]$,
let $Z=J_C^{-1}(Y_f\circ C)$. The chain rule gives
\[
 \alpha_{\mathbf x}(Z)=f\circ C,\qquad
 \Lie_Z\alpha_{\mathbf x}
       =C^*(\Lie_{Y_f}\alpha_{\mathbf u})
       =(f_t\circ C)\alpha_{\mathbf x}.
\]
The uniqueness established in \eqref{lie:eq:contactX} implies
$Z=Y_{f\circ C}$. Since $C$ fixes $t$ and its other components are
independent of $t$, one obtains
\[
 \jb{f\circ C}{g\circ C}
  =Y_{f\circ C}(g\circ C)-(g\circ C)\partial_t(f\circ C)
  =\jb{f}{g}\circ C.
\]
The components of $C$ are algebraically independent by the same
minimal-degree argument. Thus composition gives an embedding of
$K_{2m+1}$.
At $t=0$ and $\mathbf p=0$, the collision points exclude $x$ from
the image on functions, so $Y_x$ is absent from the image on fields.
The formal inverse of $C$ gives arbitrary jets of contact
Hamiltonians; formula~\eqref{lie:eq:contactX} transfers an error in
$\mm^{N+1}$ to an error in $\mm^NW_{2m+1}$.
All four images are simple by their isomorphisms with the ambient
algebras, whose simplicity was proved in Section~\ref{lie:sec:ambient}.
\end{proof}

\clearpage
\part{Prehomogeneous quiver representations}\label{part:quiver}

\section{Introduction}\label{quiver:sec:introduction}

A representation of a quiver is a collection of vector spaces and linear
maps indexed by its vertices and arrows. Fixing the dimensions gives an
affine space of matrices, on which the product of the vertex general
linear groups acts by change of bases. The existence of a dense orbit
means that a nonempty open set of these matrix collections has a single
isomorphism class. Dimension vectors with this property are called
prehomogeneous.

Reflection functors connect this orbit problem with the root system of
the underlying graph. Bernstein, Gel'fand and Ponomarev
\cite{BGP73} constructed reflection functors at sinks and sources by
taking kernels and cokernels of the incident maps. These constructions
realize the corresponding simple reflections on dimension vectors in
their natural domains. Kac \cite{Kac80a} developed the relation between
representations of arbitrary graphs, infinite root systems and invariant
theory. In \cite[\S2.8(b), p.~87]{Kac80a}, he proposed a reduction
criterion for the existence of a dense orbit using modified sink and
source reflections.

The limitation of that criterion was recorded by Kac in
\cite[\S3(d), p.~326]{Kac80b}. He attributed to Ringel the example
\[
  1\rightrightarrows2\longrightarrow3,
  \qquad d=(3,6,1).
\]
This dimension vector is prehomogeneous and cannot be reduced to zero
using those reflections alone. Kac therefore also allowed reversal of
an individual arrow when the stabilizer of general deleted-arrow data
has equal maximal orbit dimensions on the arrow space and its dual.
He denoted by $D$ the set obtained using both operations, and by $D_1$
the set obtained using reflections alone. In the same remark he observed
that Ringel's vector belongs to $D$. The revised conjecture, stated in
\cite[\S3(d), p.~325]{Kac80b}, asserts that the prehomogeneous dimension
vectors are precisely the elements of $D$.

The distinction between the two operations can be seen directly in
Ringel's example. Reversing its single arrow between vertices $2$ and
$3$ makes the middle vertex a sink. The subsequent reflections can
then reduce the dimensions to zero. Section~\ref{quiver:sec:ringel} gives the
stabilizer calculation and the complete reduction. Reflection
constructions for hereditary algebras were also studied by Ringel in
\cite{Ringel80}; the reduction example above is cited here from Kac's
explicit account.

For acyclic quivers, the canonical decomposition records the dimensions
of the indecomposable summands of a general representation. Kac
\cite[\S1.21, Proposition~(c)]{Kac83} characterized prehomogeneity by
the occurrence of only real roots in this decomposition. Schofield
\cite{Schofield92} gave a recursive procedure for determining the
decomposition using the Euler form and generic dimensions of spaces of
homomorphisms and extensions. Derksen and Weyman \cite{DW02} gave an
algorithm in terms of exceptional sequences and the Euler form. Their
later treatment \cite[\S2.4]{DW11} formulates the dense-orbit criterion
using real Schur roots: these are dimension vectors of representations
with scalar endomorphisms and no self-extensions. Kac's reduction
conjecture specifies the individual operations by which a dimension
vector should reach zero.

In this part we use a three-vertex chain with at least two parallel
arrows in each of its two links. For integers $r,s\geq2$, $c\geq1$ and
$a\geq rsc$, the dimension vector $(a,ra,c)$ has an explicit open orbit.
Every sequence of sink and source reflections keeps all three
coordinates positive. At each such state, reversing an individual
arrow creates a directed two-cycle. The trace around that cycle
precludes a dense orbit, and hence precludes the reversal allowed by
Kac. This proves that $(a,ra,c)$ lies outside $D$.
The example with $r=s=2$ and $(a,ra,c)=(4,8,1)$ has scalar endomorphism
ring. We give its matrices, an integer inverse for an $80\times80$ submatrix of
the orbit differential, and the complete sparse matrix and verification
code in Sections~\ref{quiver:app:matrix} and~\ref{quiver:app:code}.

\section{The reduction operations and the main theorem}
\label{quiver:sec:operations}

Let $k$ be an algebraically closed field, of arbitrary characteristic.
Let $Q=(Q_0,Q_1)$ be a finite quiver. Parallel arrows are separate
elements of $Q_1$. For $d=(d_i)_{i\in Q_0}\in\N^{Q_0}$, set
\[
 \Rep(Q,d)=\bigoplus_{b:u\to v\in Q_1}
       \Hom_k(k^{d_u},k^{d_v}),
 \qquad G_d=\prod_{i\in Q_0}\GL_{d_i}(k).
\]
Write $I_n$ for the $n\times n$ identity matrix.
Here $\GL_0(k)$ is the trivial group. The action is
$(g\cdot M)_b=g_vM_bg_u^{-1}$. We use the full representation space
of $Q$, with no path relations. A pair $(Q,d)$ is
\emph{prehomogeneous} if $G_d$ has a dense orbit in $\Rep(Q,d)$.
Such an orbit is open: an orbit is constructible, so a dense orbit
contains a nonempty open subset, and its translates cover the orbit.

For a representation $M$, its endomorphism space $\End_Q(M)$ consists of the
tuples $(T_i)_{i\in Q_0}$ with $T_i\in\End_k(k^{d_i})$ and
$T_vM_b=M_bT_u$ for each arrow $b:u\to v$. These are linear
equations in the entries of the $T_i$. The stabilizer of $M$ is
the open subset where every $T_i$ is invertible. It contains the
identity, so it is smooth and has the dimension of this linear
space in every characteristic.

A vertex is a \emph{sink} if no arrow starts there and a
\emph{source} if no arrow ends there. An isolated vertex is both.
The two operations of \cite[\S3(d)]{Kac80b} have the following form.

\smallskip
\noindent\textbf{(a) Modified reflection.}
Choose a sink or source $i$. Reverse all arrows incident with $i$,
leave the other coordinates unchanged, and replace $d_i$ by
\begin{equation}\label{quiver:eq:modified}
 d_i' =\max\left\{0,
       \sum_{b\text{ incident with }i}
                 d_{\text{other endpoint of }b}-d_i\right\}.
\end{equation}
Each parallel arrow contributes one term to the sum.

\smallskip
\noindent\textbf{(b) Admissible arrow reversal.}
Choose one arrow $b:u\to v$ and put
\[
 U=\Rep(Q\setminus\{b\},d),\qquad
 W=\Hom_k(k^{d_u},k^{d_v}).
\]
Let $H$ be the stabilizer in $G_d$ of a general point of $U$.
The arrow $b$ may be reversed, with $d$ unchanged, if
\begin{equation}\label{quiver:eq:admissible}
 \max_{w\in W}\dim H\cdot w
   =\max_{\lambda\in W^*}\dim H\cdot\lambda.
\end{equation}
The pairing $(X,Y)\mapsto\tr(YX)$ identifies the dual representation
$W^*$ with $\Hom_k(k^{d_v},k^{d_u})$. Along the prehomogeneous
states used below, $U$ has an open orbit. Its point stabilizers
are conjugate, which specifies $H$ in \eqref{quiver:eq:admissible}.

\begin{definition}
The set $D(Q)$ consists of the dimension vectors that can be transformed
to zero by a finite sequence of operations \textup{(a)} and
\textup{(b)}. The orientation is updated after every operation.
The subset $D_1(Q)$ is defined by using only \textup{(a)}.
\end{definition}

Kac's 1980 conjecture \cite[\S3(d)]{Kac80b} asserts
\[
  (Q,d)\text{ is prehomogeneous}\quad\Longleftrightarrow\quad d\in D(Q).
\]

For positive integers $r,s$, let $Q_{r,s}$ have three vertices,
$r$ arrows from $1$ to $2$, $s$ arrows from $2$ to $3$, and no
other arrows. Thus
\[
 Q_{r,s}:\qquad 1\xrightarrow{\ r\ }2\xrightarrow{\ s\ }3,
\]
where each label is an arrow multiplicity.

\begin{theorem}\label{quiver:thm:main}
Let $r,s\geq2$, $c\geq1$ and $a\geq rsc$ be integers, and set
$d=(a,ra,c)$. Then $\Rep(Q_{r,s},d)$ has an open $G_d$-orbit and
$d\notin D(Q_{r,s})$.
\end{theorem}

In particular, the quiver $1\rightrightarrows2\rightrightarrows3$
with dimension vector $(4,8,1)$ is a counterexample to the conjecture.

\section{Preservation of the dense-orbit property}

\begin{lemma}\label{quiver:lem:reflection}
The pairs before and after operation \textup{(a)} are prehomogeneous
simultaneously.
\end{lemma}
\begin{proof}
An open orbit meets every nonempty invariant open subset of the
irreducible representation space, and is then contained in that subset.
We may therefore work on the full-rank loci below.
Suppose first that $i$ is a sink. Let $V=k^{d_i}$ and
$E=\bigoplus_{b:j\to i}k^{d_j}$, and put $n=\dim V$, $m=\dim E$.
Let $U$ be the direct sum of the spaces for the other arrows, and let
$G'=\prod_{j\ne i}\GL_{d_j}(k)$. The incident maps combine into
one map $f:E\to V$, so the representation space is
$U\times\Hom(E,V)$. A repeated vertex in $E$ is acted on by the
same element of its vertex group on each occurrence.

Assume $n\leq m$. The surjections $E\to V$ form a nonempty open
set. The map
\[
 (u,f)\longmapsto(u,\ker f)
\]
takes this set onto $U\times\Gr(m-n,E)$, where $\Gr(t,E)$ denotes
the variety of $t$-dimensional subspaces of $E$. Its fibre over
$(u,L)$ consists of the isomorphisms $E/L\to V$, and is a single
$\GL(V)$-orbit. The map is locally a product with $\GL(V)$:
on a standard Grassmannian chart a fixed complementary subspace
trivializes the quotient $E/L$.

After reflection, the dimension at $i$ is $m-n$ and the incident
maps combine into a map $h:k^{m-n}\to E$. The injections form a
nonempty open set. The map $(u,h)\mapsto(u,\operatorname{im}h)$
has the same target $U\times\Gr(m-n,E)$ and is locally a product
with $\GL_{m-n}(k)$. Both maps are $G'$-equivariant. In each case,
the inverse image of a $G'$-orbit in the target is a single orbit
of the full vertex group. Since the maps are surjective and open,
that inverse image is open exactly when the base orbit is open.
Thus the two representation spaces have open orbits simultaneously.
This also covers $n=m$ and $n=0$.

If $n>m$, use the open set of injections $E\to V$.
The group $\GL(V)$ acts transitively on these injections. For a
fixed injection $f$ and any $g'\in G'$, write $g'_E$ for the
induced automorphism of $E$. The automorphism $f g'_E f^{-1}$ of
$f(E)$ extends, using a complementary subspace, to an automorphism
of $V$. Hence the inverse image of each $G'$-orbit in $U$ is
one $G'\times\GL(V)$-orbit in the injection locus. Projection to
$U$ is open, so an open orbit exists there exactly when one exists
in $U$. Formula~\eqref{quiver:eq:modified} gives dimension zero at $i$;
the reflected representation space is $U$, with group $G'$.

For a source, dualizing every vertex space and every arrow map
interchanges sources and sinks. Transpose inverse on each vertex
group makes this an equivariant isomorphism of the corresponding
orbit problems. The sink argument therefore proves the source case.
\end{proof}

\begin{lemma}\label{quiver:lem:reversal}
A legal operation \textup{(b)} applied to a prehomogeneous pair
produces a prehomogeneous pair.
\end{lemma}
\begin{proof}
Use $U,W$ as in Section~\ref{quiver:sec:operations}, and write $G=G_d$.
The projection of a dense $G$-orbit in $U\oplus W$ is a dense
$G$-orbit in $U$, hence is open. Choose a point $u$ on this orbit
and put $H=G_u$. For every $w\in W$, the stabilizer of $(u,w)$
in $G$ is $H_w=\{h\in H:h\cdot w=w\}$. The dimension formula for
orbits gives
\begin{align*}
 \dim G\cdot(u,w)
 &=\dim G-\dim H_w\\
 &=(\dim G-\dim H)+(\dim H-\dim H_w)\\
 &=\dim U+\dim H\cdot w.
\end{align*}
The dense orbit in $U\oplus W$ therefore gives an $H$-orbit of
dimension $\dim W$. Equality~\eqref{quiver:eq:admissible} gives an
$H$-orbit of dimension $\dim W^*=\dim W$ in $W^*$.
Applying the same formula to $U\oplus W^*$ gives a $G$-orbit
whose dimension equals that of the whole space. Its closure is the
whole irreducible affine space, so the orbit is open.
\end{proof}

\section{The open orbit}

Write a representation of $Q_{r,s}$ of dimension $(a,ra,c)$ as
\[
 A_i:k^a\longrightarrow k^{ra}\quad(1\leq i\leq r),\qquad
 B_j:k^{ra}\longrightarrow k^c\quad(1\leq j\leq s).
\]
Set
\begin{equation}\label{quiver:eq:AandC}
 A=[A_1\ \cdots\ A_r],\qquad
 C=\begin{bmatrix}
 B_1A_1\\ \vdots\\ B_1A_r\\
 B_2A_1\\ \vdots\\ B_sA_r
 \end{bmatrix}.
\end{equation}
Thus $A$ is an $ra\times ra$ matrix and $C$ is an $rsc\times a$
matrix; the blocks of $C$ are ordered first by $j$ and then by $i$.

\begin{proposition}\label{quiver:prop:orbit}
If $a\geq rsc$, the conditions
\begin{equation}\label{quiver:eq:open}
 \det A\ne0,\qquad\rank C=rsc
\end{equation}
define a nonempty open $G_{(a,ra,c)}$-orbit.
\end{proposition}
\begin{proof}
Choose the $A_i$ as the standard inclusions of the $r$ consecutive
$a$-dimensional blocks, so that $A=I_{ra}$. Choose
$C=[I_{rsc}\ 0]$. Its consecutive $c\times a$ blocks uniquely
specify the blocks of the matrices $B_j$, giving
\eqref{quiver:eq:open}. Thus this polynomial open condition is nonempty.

Under $(g_1,g_2,g_3)\in G_{(a,ra,c)}$ the matrices transform as
\[
 A\longmapsto g_2A\diag(g_1^{-1},\ldots,g_1^{-1}),\qquad
 C\longmapsto\diag(g_3,\ldots,g_3)Cg_1^{-1},
\]
with $r$ copies in the first diagonal matrix and $rs$ in the
second. Hence the conditions are invariant. For any representation
satisfying them, the choice $g_1=I_a$, $g_2=A^{-1}$ and $g_3=I_c$
normalizes $A$ to $I_{ra}$.

The transformations preserving this normalization are exactly
\[
 (g,\diag(g,\ldots,g),h),\qquad g\in\GL_a(k),\quad h\in\GL_c(k).
\]
They act on $C$ by $C\mapsto\diag(h,\ldots,h)Cg^{-1}$.
The subgroup with $h=I_c$ is transitive on the surjections
$k^a\to k^{rsc}$. Indeed, for two surjections $C,C'$, choose
sections $\sigma,\sigma'$ of them and bases of their kernels. Define $g$ by
mapping a chosen basis of $\ker C$ to the chosen basis of $\ker C'$
and by $g(\sigma(v))=\sigma'(v)$ for every $v\in k^{rsc}$.
Then $C'g=C$, so $C'=Cg^{-1}$. Thus every point of
\eqref{quiver:eq:open} belongs to the same orbit.
\end{proof}

The endomorphism dimension of this orbit can also be read from the
normal form. Put $p=rsc$ and $t=a-p$, and let $M$ be the representation
with $A=I_{ra}$ and $C=[I_p\ 0]$.
An endomorphism is a triple $(P,R,H)$ of matrices of sizes
$a\times a$, $ra\times ra$ and $c\times c$, respectively, satisfying
$R=\diag(P,\ldots,P)$ and
\[
 CP=\diag(H,\ldots,H)C.
\]
The first $p$ rows of $P$ must therefore be
$[\diag(H,\ldots,H)\ 0]$, while its last $t$ rows are arbitrary.
It follows that
\begin{equation}\label{quiver:eq:enddimension}
 \dim\End_{Q_{r,s}}(M)=c^2+ta=a^2+c^2-rsac.
\end{equation}
The stabilizer has the same dimension. Subtracting
\eqref{quiver:eq:enddimension} from
$\dim G_{(a,ra,c)}=a^2+r^2a^2+c^2$ gives
$r^2a^2+rsac=\dim\Rep(Q_{r,s},(a,ra,c))$.

\section{All admissible reflection sequences}

\begin{lemma}\label{quiver:lem:positive}
Let $r,s\geq2$. Start with the orientation $Q_{r,s}$ and positive
coordinates $x,y,z$ satisfying $y>\max\{x,z\}$. Every finite
sequence of operations \textup{(a)} keeps all three coordinates
strictly positive.
\end{lemma}
\begin{proof}
First consider the ordinary linear reflections
\begin{align*}
 E_1(x,y,z)&=(ry-x,y,z),\\
 E_3(x,y,z)&=(x,y,sy-z),\\
 F(x,y,z)&=(x,rx+sz-y,z).
\end{align*}
They satisfy
\begin{equation}\label{quiver:eq:relations}
 E_1^2=E_3^2=F^2=1,\qquad E_1E_3=E_3E_1.
\end{equation}
These identities concern linear maps on $\mathbb R^3$.

Record each bundle direction by a bit: $1$ means left to right,
and $0$ means right to left. Initially the bits are $(1,1)$.
The endpoints are always sources or sinks. Reflection at endpoint
$1$ toggles the first bit, and reflection at endpoint $3$ toggles
the second. The middle vertex is a source or sink exactly when the
bits differ; its reflection toggles both bits, which remain different.

Consider a word whose reflections are admissible for these orientations.
Using \eqref{quiver:eq:relations}, reduce each consecutive block of endpoint
reflections to one element of
\[
 K=\{1,E_1,E_3,E_1E_3\}.
\]
If an identity endpoint block lies between two $F$'s, cancel the two
$F$'s and combine the neighbouring endpoint blocks. Repeating this
procedure terminates, because each cancellation reduces the number of
$F$'s by two. Endpoint commutations preserve admissibility since both
endpoints are always available. Each cancellation restores the same
orientation, so the suffix remains admissible. The final linear map
is unchanged by all these steps.

If the reduced word contains an $F$, the block before its first $F$
must toggle exactly one of the two initially equal bits. It is
therefore $E_1$ or $E_3$. Between two consecutive remaining $F$'s,
the nonidentity endpoint block must preserve the condition that the
bits differ. It is therefore $E_1E_3$. The terminal endpoint block
is arbitrary. Consequently every reduced word with an $F$ has the
following form, written in chronological order:
\begin{equation}\label{quiver:eq:normal}
 E_i,\ F,\ \underbrace{(E_1E_3,F),\ldots,(E_1E_3,F)}_{n\text{ blocks}},
 \ E,
 \qquad i\in\{1,3\},\ n\geq0,\ E\in K.
\end{equation}
A word with no $F$ reduces to one element of $K$.

Suppose $y>\max\{x,z\}>0$. Put $X=ry-x$ and $Z=sy-z$.
Since $r,s\geq2$, we have $X>y>0$ and $Z>y>0$.
Thus every endpoint block in $K$ gives positive coordinates,
including both intermediate steps of $E_1E_3$.

For the first pair $E_1,F$ in \eqref{quiver:eq:normal}, the new middle
coordinate is $Y=rX+sz-y$, and
\[
 Y-X=(r-1)X+sz-y>0,\qquad
 Y-z=rX+(s-1)z-y>0.
\]
For the first pair $E_3,F$, it is $Y=rx+sZ-y$, and
\[
 Y-x=(r-1)x+sZ-y>0,\qquad
 Y-Z=rx+(s-1)Z-y>0.
\]
In either case the new middle coordinate strictly exceeds both
new endpoints. For each later block $E_1E_3,F$, the new endpoints
are $X,Z>y$ and the new middle coordinate is $Y=rX+sZ-y$.
Then
\[
 Y-X=(r-1)X+sZ-y>0,\qquad
 Y-Z=rX+(s-1)Z-y>0.
\]
Induction through \eqref{quiver:eq:normal}, followed by its last endpoint
block, proves that the final value of every orientation-admissible
ordinary word is positive.

Every prefix of an orientation-admissible word is itself admissible.
Its ordinary linear value is therefore positive. Now suppose that a
sequence of the modified reflections \eqref{quiver:eq:modified} first
produces a zero coordinate. Before that step it agrees with the
ordinary linear sequence. At that step the ordinary new coordinate
would be nonpositive. This contradicts positivity for the corresponding
prefix. Thus all modified reflections agree with the ordinary ones
along the sequence, and all its coordinates stay positive.
\end{proof}

\section{Excluding arrow reversals}

\begin{lemma}\label{quiver:lem:cycle}
If a quiver contains opposite arrows between two vertices of positive
dimensions, its full representation space has no dense base-change orbit.
\end{lemma}
\begin{proof}
Write the two maps as $X:k^u\to k^v$ and $Y:k^v\to k^u$, where
$u,v>0$. A change of bases conjugates $YX$, so $\tr(YX)$ is an
invariant polynomial. Choose first basis vectors $e_1,f_1$ at these
vertices. Let $X(e_1)=f_1$, $Y(f_1)=t e_1$, and let both maps
vanish on the other basis vectors. Then $\tr(YX)=t$, so the
invariant is nonconstant over $k$. An invariant polynomial constant
on a dense orbit is constant on the whole space, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{quiver:thm:main}]
Proposition~\ref{quiver:prop:orbit} gives the open orbit. The inequalities
$a\geq rsc$, $r,s\geq2$ and $c\geq1$ imply
$ra>\max\{a,c\}>0$. Lemma~\ref{quiver:lem:positive} therefore applies
to every sequence consisting of operations~(a).

Suppose that a finite reduction from $(Q_{r,s},(a,ra,c))$ to zero
contains an operation~(b), and consider its first occurrence.
All preceding operations are of type~(a). At the resulting state,
all vertex dimensions are positive by Lemma~\ref{quiver:lem:positive},
and there is an open orbit by Lemma~\ref{quiver:lem:reflection}.
Each parallel bundle is still uniformly oriented, because every
previous reflection reversed all incident arrows.

Reversing an individual arrow leaves an arrow in the opposite
direction in the same bundle, since $r,s\geq2$.
Lemma~\ref{quiver:lem:cycle} shows that the new state has no dense orbit.
Lemma~\ref{quiver:lem:reversal} shows that a legal operation~(b) would
give a dense orbit. This contradiction excludes the first
operation~(b).

The reduction would consequently consist entirely of operations~(a).
By Lemma~\ref{quiver:lem:positive}, every coordinate would remain positive,
so the reduction could not reach zero. Thus $d\notin D(Q_{r,s})$.
\end{proof}

\section{Ringel's earlier example}\label{quiver:sec:ringel}

For comparison with the change from $D_1$ to $D$ in
\cite[\S3(d)]{Kac80b}, consider $1\rightrightarrows2\to3$ with
dimension vector $(3,6,1)$. Denote the arrows by
$A_1,A_2:k^3\to k^6$ and $B:k^6\to k$.
After deleting $B$, the locus where $[A_1\ A_2]$ is invertible
is one open orbit. Normalize $A_1,A_2$ to the two standard
inclusions. Its stabilizer is
\[
 H=\{(g,\diag(g,g),\lambda):
            g\in\GL_3(k),\ \lambda\in k^*\}.
\]
On the arrow space $\Hom(k^6,k)$, write $B=(b_1,b_2)$ as two
rows of length three. The condition that these rows are independent
defines an open orbit under $H$, because the right action of
$\GL_3(k)$ is transitive on matrices of row rank two.
On the dual arrow space $\Hom(k,k^6)$, a map is a pair of
columns of length three. The independent pairs form an open orbit
under the left action of $\GL_3(k)$. Both maximal orbit dimensions
are six. Thus the single arrow $2\to3$ can be reversed by~(b).

After that reversal, the following table gives a complete reduction.
An orientation entry displays the directions of the double link and
the single link, respectively.
\begin{center}
\begin{tabular}{cll}
\toprule
Operation just performed & Orientation & Dimension vector\\
\midrule
(b), at $2\to3$ & $1\rightrightarrows2\leftarrow3$ & $(3,6,1)$\\
(a), at $2$ & $1\leftleftarrows2\to3$ & $(3,1,1)$\\
(a), at $1$ & $1\rightrightarrows2\to3$ & $(0,1,1)$\\
(a), at $3$ & $1\rightrightarrows2\leftarrow3$ & $(0,1,0)$\\
(a), at $2$ & $1\leftleftarrows2\to3$ & $(0,0,0)$\\
\bottomrule
\end{tabular}
\end{center}
The four changed coordinates are
$2\cdot3+1-6=1$, $\max\{0,2\cdot1-3\}=0$,
$1-1=0$, and $\max\{0,2\cdot0+0-1\}=0$.
This verifies $(3,6,1)\in D$ directly.

\section{An integral certificate for \texorpdfstring{$(4,8,1)$}{(4,8,1)}}
\label{quiver:sec:certificate}

For $r=s=2$, take the four integer matrices
\begin{equation}\label{quiver:eq:explicit}
 A_1=\begin{bmatrix}I_4\\0\end{bmatrix},\qquad
 A_2=\begin{bmatrix}0\\I_4\end{bmatrix},\qquad
 \begin{aligned}
 B_1&=(1,0,0,0,0,1,0,0),\\
 B_2&=(0,0,1,0,0,0,0,1).
 \end{aligned}
\end{equation}
The rows $B_1A_1,B_1A_2,B_2A_1,B_2A_2$ are, in that order,
the four standard coordinate rows. An endomorphism $(P,R,t)$
satisfies $RA_i=A_iP$, whence $R=\diag(P,P)$.
The equalities $tB_j=B_jR$ then give, successively, the four rows
of $P=tI_4$. Hence the endomorphism ring is $k$ and the stabilizer
is the common scalar group $k^*$.

The orbit dimension is therefore
\[
 (4^2+8^2+1)-1=80
   =2\cdot4\cdot8+2\cdot8
   =\dim\Rep(Q_{2,2},(4,8,1)).
\]
The orbit differential is the integral linear map
\begin{equation}\label{quiver:eq:differential}
 \begin{gathered}
 \partial:\Mat_{4\times4}(\Z)\oplus\Mat_{8\times8}(\Z)\oplus\Z
 \longrightarrow
   \Mat_{8\times4}(\Z)^2\oplus\Mat_{1\times8}(\Z)^2,\\
 (P,R,t)\longmapsto
 (RA_1-A_1P,RA_2-A_2P,tB_1-B_1R,tB_2-B_2R).
 \end{gathered}
\end{equation}
Here $\Mat_{m\times n}(\Z)$ denotes integer matrices of that size.
Use row-major order within each matrix, the domain order $(P,R,t)$,
and the four displayed output blocks. The resulting matrix $J$
has size $80\times81$. Let $J_0$ be its first eighty columns,
corresponding to the restriction $t=0$.

\begin{proposition}\label{quiver:prop:integral}
The map with matrix $J_0$ is an isomorphism of free abelian groups.
In the specified coordinate order, $\det J_0=1$.
\end{proposition}
\begin{proof}
We first give its inverse with integer coefficients. For arbitrary
output data $U_1,U_2\in\Mat_{8\times4}(\Z)$ and
$v_1,v_2\in\Mat_{1\times8}(\Z)$, put
\[
 U=[U_1\ U_2],\qquad w_j=-v_j-B_jU\quad(j=1,2).
\]
Write $w_{j,\nu}$ for the $\nu$th coordinate of $w_j$ and define
\begin{equation}\label{quiver:eq:integerinverse}
 P=\begin{bmatrix}
 w_{1,1}&w_{1,2}&w_{1,3}&w_{1,4}\\
 w_{1,5}&w_{1,6}&w_{1,7}&w_{1,8}\\
 w_{2,1}&w_{2,2}&w_{2,3}&w_{2,4}\\
 w_{2,5}&w_{2,6}&w_{2,7}&w_{2,8}
 \end{bmatrix},\qquad R=U+\diag(P,P).
\end{equation}
The first two blocks of \eqref{quiver:eq:differential} are $U_1,U_2$.
Moreover $B_1\diag(P,P)=w_1$ and
$B_2\diag(P,P)=w_2$, by the positions of the nonzero entries of
$B_1,B_2$. Thus
$-B_jR=-B_jU-w_j=v_j$. This proves surjectivity over $\Z$.
The same equations force \eqref{quiver:eq:integerinverse}, so the inverse
is unique. Consequently $\det J_0=\pm1$.

For the sign, change the domain coordinates from $(P,R)$ to
$(P,Z)$, where $Z=R-\diag(P,P)$. This change has determinant one.
The first sixty-four output coordinates are the entries of the first
four columns of $Z$ followed by those of its last four columns, each
in row-major order. Reordering these into the row-major order of $Z$ has
$16\binom82=448$ inversions, hence positive sign.
Add $B_jZ$ to each last output row. These row operations have
determinant one and leave the last sixteen coordinates equal to
the negative entries of $P$, in row-major order. Finally moving
the sixteen $P$ coordinates past the sixty-four $Z$ coordinates
has sign $(-1)^{16\cdot64}=1$, and negating sixteen coordinates
has sign $(-1)^{16}=1$. Thus the total determinant is $1$.
\end{proof}

Reduction of the inverse \eqref{quiver:eq:integerinverse} modulo any prime
shows directly that the differential has rank eighty in every
characteristic. The vector with blocks $(I_4,I_8,1)$ spans its
one-dimensional kernel.

\clearpage
\section{The complete matrix certificate}
\label{quiver:app:matrix}

The column numbers of $J$ are
\[
 P_{ij}:4(i-1)+j\quad(1\leq i,j\leq4),\qquad
 R_{ij}:16+8(i-1)+j\quad(1\leq i,j\leq8),\qquad t:81.
\]
The rows for the first arrow are $4(i-1)+j$, and those for the
second are $32+4(i-1)+j$, with $1\leq i\leq8$, $1\leq j\leq4$.
Rows $64+j$ and $72+j$, for $1\leq j\leq8$, correspond to the
third and fourth arrows. In the table below, $+c$ means that
column $c$ has entry $1$, and $-c$ means that it has entry $-1$.
All unlisted entries are zero. The table gives all eighty rows
and all 132 nonzero entries of $J$.

\begin{center}
\small
\begin{longtable}{r@{\quad}l@{\qquad}r@{\quad}l}
\toprule
Row & Signed columns & Row & Signed columns\\
\midrule
\endfirsthead
\toprule
Row & Signed columns & Row & Signed columns\\
\midrule
\endhead
1 & $-1,\ +17$ & 41 & $+37$\\
2 & $-2,\ +18$ & 42 & $+38$\\
3 & $-3,\ +19$ & 43 & $+39$\\
4 & $-4,\ +20$ & 44 & $+40$\\
5 & $-5,\ +25$ & 45 & $+45$\\
6 & $-6,\ +26$ & 46 & $+46$\\
7 & $-7,\ +27$ & 47 & $+47$\\
8 & $-8,\ +28$ & 48 & $+48$\\
9 & $-9,\ +33$ & 49 & $-1,\ +53$\\
10 & $-10,\ +34$ & 50 & $-2,\ +54$\\
11 & $-11,\ +35$ & 51 & $-3,\ +55$\\
12 & $-12,\ +36$ & 52 & $-4,\ +56$\\
13 & $-13,\ +41$ & 53 & $-5,\ +61$\\
14 & $-14,\ +42$ & 54 & $-6,\ +62$\\
15 & $-15,\ +43$ & 55 & $-7,\ +63$\\
16 & $-16,\ +44$ & 56 & $-8,\ +64$\\
17 & $+49$ & 57 & $-9,\ +69$\\
18 & $+50$ & 58 & $-10,\ +70$\\
19 & $+51$ & 59 & $-11,\ +71$\\
20 & $+52$ & 60 & $-12,\ +72$\\
21 & $+57$ & 61 & $-13,\ +77$\\
22 & $+58$ & 62 & $-14,\ +78$\\
23 & $+59$ & 63 & $-15,\ +79$\\
24 & $+60$ & 64 & $-16,\ +80$\\
25 & $+65$ & 65 & $-17,\ -57,\ +81$\\
26 & $+66$ & 66 & $-18,\ -58$\\
27 & $+67$ & 67 & $-19,\ -59$\\
28 & $+68$ & 68 & $-20,\ -60$\\
29 & $+73$ & 69 & $-21,\ -61$\\
30 & $+74$ & 70 & $-22,\ -62,\ +81$\\
31 & $+75$ & 71 & $-23,\ -63$\\
32 & $+76$ & 72 & $-24,\ -64$\\
33 & $+21$ & 73 & $-33,\ -73$\\
34 & $+22$ & 74 & $-34,\ -74$\\
35 & $+23$ & 75 & $-35,\ -75,\ +81$\\
36 & $+24$ & 76 & $-36,\ -76$\\
37 & $+29$ & 77 & $-37,\ -77$\\
38 & $+30$ & 78 & $-38,\ -78$\\
39 & $+31$ & 79 & $-39,\ -79$\\
40 & $+32$ & 80 & $-40,\ -80,\ +81$\\
\bottomrule
\end{longtable}
\end{center}

\clearpage
\subsection*{The integral inverse}
Let $S=J_0^{-1}$. Its rows are indexed by the entries of $(P,R)$;
its columns are indexed by the entries of $(U_1,U_2,v_1,v_2)$, in
the row-major orders of \eqref{quiver:eq:differential}. The following table
gives all eighty rows and all 176 nonzero entries, using the same
signed-column convention. Every unlisted entry is zero.

\begin{center}
\small
\begin{longtable}{r@{\quad}l@{\qquad}r@{\quad}l}
\toprule
Row & Signed columns & Row & Signed columns\\
\midrule
\endfirsthead
\toprule
Row & Signed columns & Row & Signed columns\\
\midrule
\endhead
1 & $-1,\ -21,\ -65$ & 41 & $+13,\ -41,\ -61,\ -77$\\
2 & $-2,\ -22,\ -66$ & 42 & $+14,\ -42,\ -62,\ -78$\\
3 & $-3,\ -23,\ -67$ & 43 & $+15,\ -43,\ -63,\ -79$\\
4 & $-4,\ -24,\ -68$ & 44 & $+16,\ -44,\ -64,\ -80$\\
5 & $-33,\ -53,\ -69$ & 45 & $+45$\\
6 & $-34,\ -54,\ -70$ & 46 & $+46$\\
7 & $-35,\ -55,\ -71$ & 47 & $+47$\\
8 & $-36,\ -56,\ -72$ & 48 & $+48$\\
9 & $-9,\ -29,\ -73$ & 49 & $+17$\\
10 & $-10,\ -30,\ -74$ & 50 & $+18$\\
11 & $-11,\ -31,\ -75$ & 51 & $+19$\\
12 & $-12,\ -32,\ -76$ & 52 & $+20$\\
13 & $-41,\ -61,\ -77$ & 53 & $-1,\ -21,\ +49,\ -65$\\
14 & $-42,\ -62,\ -78$ & 54 & $-2,\ -22,\ +50,\ -66$\\
15 & $-43,\ -63,\ -79$ & 55 & $-3,\ -23,\ +51,\ -67$\\
16 & $-44,\ -64,\ -80$ & 56 & $-4,\ -24,\ +52,\ -68$\\
17 & $-21,\ -65$ & 57 & $+21$\\
18 & $-22,\ -66$ & 58 & $+22$\\
19 & $-23,\ -67$ & 59 & $+23$\\
20 & $-24,\ -68$ & 60 & $+24$\\
21 & $+33$ & 61 & $-33,\ -69$\\
22 & $+34$ & 62 & $-34,\ -70$\\
23 & $+35$ & 63 & $-35,\ -71$\\
24 & $+36$ & 64 & $-36,\ -72$\\
25 & $+5,\ -33,\ -53,\ -69$ & 65 & $+25$\\
26 & $+6,\ -34,\ -54,\ -70$ & 66 & $+26$\\
27 & $+7,\ -35,\ -55,\ -71$ & 67 & $+27$\\
28 & $+8,\ -36,\ -56,\ -72$ & 68 & $+28$\\
29 & $+37$ & 69 & $-9,\ -29,\ +57,\ -73$\\
30 & $+38$ & 70 & $-10,\ -30,\ +58,\ -74$\\
31 & $+39$ & 71 & $-11,\ -31,\ +59,\ -75$\\
32 & $+40$ & 72 & $-12,\ -32,\ +60,\ -76$\\
33 & $-29,\ -73$ & 73 & $+29$\\
34 & $-30,\ -74$ & 74 & $+30$\\
35 & $-31,\ -75$ & 75 & $+31$\\
36 & $-32,\ -76$ & 76 & $+32$\\
37 & $+41$ & 77 & $-41,\ -77$\\
38 & $+42$ & 78 & $-42,\ -78$\\
39 & $+43$ & 79 & $-43,\ -79$\\
40 & $+44$ & 80 & $-44,\ -80$\\
\bottomrule
\end{longtable}
\end{center}

\clearpage
\subsection*{The elimination record}
For step $\ell=1,\ldots,79$ of the fraction-free elimination in
Section~\ref{quiver:app:code}, let $\rho_\ell$ be the position of the chosen
pivot row in the current matrix before the row swap, $\pi_\ell$ the
pivot after that swap, and $\epsilon_\ell$ the cumulative row-swap
sign through step $\ell$. The divisor is $\delta_1=1$ and
$\delta_\ell=\pi_{\ell-1}$ for $\ell\ge2$. The complete pivot record is

\begin{center}
\small
\begin{longtable}{rrrrr@{\qquad}rrrrr}
\toprule
$\ell$ & $\rho_\ell$ & $\pi_\ell$ & $\delta_\ell$ & $\epsilon_\ell$ &
$\ell$ & $\rho_\ell$ & $\pi_\ell$ & $\delta_\ell$ & $\epsilon_\ell$\\
\midrule
\endfirsthead
\toprule
$\ell$ & $\rho_\ell$ & $\pi_\ell$ & $\delta_\ell$ & $\epsilon_\ell$ &
$\ell$ & $\rho_\ell$ & $\pi_\ell$ & $\delta_\ell$ & $\epsilon_\ell$\\
\midrule
\endhead
1 & 1 & -1 & 1 & 1 & 41 & 61 & -1 & 1 & -1\\
2 & 2 & 1 & -1 & 1 & 42 & 62 & 1 & -1 & 1\\
3 & 3 & -1 & 1 & 1 & 43 & 63 & -1 & 1 & -1\\
4 & 4 & 1 & -1 & 1 & 44 & 64 & 1 & -1 & 1\\
5 & 5 & -1 & 1 & 1 & 45 & 45 & 1 & 1 & 1\\
6 & 6 & 1 & -1 & 1 & 46 & 46 & 1 & 1 & 1\\
7 & 7 & -1 & 1 & 1 & 47 & 47 & 1 & 1 & 1\\
8 & 8 & 1 & -1 & 1 & 48 & 48 & 1 & 1 & 1\\
9 & 9 & -1 & 1 & 1 & 49 & 49 & 1 & 1 & 1\\
10 & 10 & 1 & -1 & 1 & 50 & 50 & 1 & 1 & 1\\
11 & 11 & -1 & 1 & 1 & 51 & 51 & 1 & 1 & 1\\
12 & 12 & 1 & -1 & 1 & 52 & 52 & 1 & 1 & 1\\
13 & 13 & -1 & 1 & 1 & 53 & 65 & -1 & 1 & -1\\
14 & 14 & 1 & -1 & 1 & 54 & 66 & 1 & -1 & 1\\
15 & 15 & -1 & 1 & 1 & 55 & 67 & -1 & 1 & -1\\
16 & 16 & 1 & -1 & 1 & 56 & 68 & 1 & -1 & 1\\
17 & 49 & -1 & 1 & -1 & 57 & 57 & 1 & 1 & 1\\
18 & 50 & 1 & -1 & 1 & 58 & 58 & 1 & 1 & 1\\
19 & 51 & -1 & 1 & -1 & 59 & 59 & 1 & 1 & 1\\
20 & 52 & 1 & -1 & 1 & 60 & 60 & 1 & 1 & 1\\
21 & 33 & 1 & 1 & -1 & 61 & 69 & -1 & 1 & -1\\
22 & 34 & 1 & 1 & 1 & 62 & 70 & 1 & -1 & 1\\
23 & 35 & 1 & 1 & -1 & 63 & 71 & -1 & 1 & -1\\
24 & 36 & 1 & 1 & 1 & 64 & 72 & 1 & -1 & 1\\
25 & 53 & -1 & 1 & -1 & 65 & 65 & 1 & 1 & 1\\
26 & 54 & 1 & -1 & 1 & 66 & 66 & 1 & 1 & 1\\
27 & 55 & -1 & 1 & -1 & 67 & 67 & 1 & 1 & 1\\
28 & 56 & 1 & -1 & 1 & 68 & 68 & 1 & 1 & 1\\
29 & 37 & 1 & 1 & -1 & 69 & 73 & -1 & 1 & -1\\
30 & 38 & 1 & 1 & 1 & 70 & 74 & 1 & -1 & 1\\
31 & 39 & 1 & 1 & -1 & 71 & 75 & -1 & 1 & -1\\
32 & 40 & 1 & 1 & 1 & 72 & 76 & 1 & -1 & 1\\
33 & 57 & -1 & 1 & -1 & 73 & 73 & 1 & 1 & 1\\
34 & 58 & 1 & -1 & 1 & 74 & 74 & 1 & 1 & 1\\
35 & 59 & -1 & 1 & -1 & 75 & 75 & 1 & 1 & 1\\
36 & 60 & 1 & -1 & 1 & 76 & 76 & 1 & 1 & 1\\
37 & 41 & 1 & 1 & -1 & 77 & 77 & -1 & 1 & 1\\
38 & 42 & 1 & 1 & 1 & 78 & 78 & 1 & -1 & 1\\
39 & 43 & 1 & 1 & -1 & 79 & 79 & -1 & 1 & 1\\
40 & 44 & 1 & 1 & 1 &  &  &  &  & \\
\bottomrule
\end{longtable}
\end{center}

The final diagonal entry and cumulative row-swap sign are both $1$,
so the determinant is $1$. All 167480 divisions have zero remainder.

\section{Exact verification code}
\label{quiver:app:code}

The following Python~3 program uses integer arithmetic and the standard
library. It constructs all columns of \eqref{quiver:eq:differential}, checks
the scalar kernel, computes $\det J_0$ by fraction-free elimination,
and verifies both products with the integer inverse
\eqref{quiver:eq:integerinverse}. Each division in elimination is checked
for zero remainder. A successful run prints the matrix size,
the number of nonzero entries, the determinant and the two inverse
identities. Section~\ref{quiver:app:matrix} prints the full matrix, its inverse and
the elimination record.

\begin{lstlisting}[language=Python]
def flatten(matrix):
    return [value for row in matrix for value in row]

def reshape(values, rows, cols):
    assert len(values) == rows * cols
    return [list(values[i * cols:(i + 1) * cols]) for i in range(rows)]

def multiply(left, right):
    assert len(left[0]) == len(right)
    columns = list(zip(*right))
    return [[sum(x * y for x, y in zip(row, col)) for col in columns]
            for row in left]

def difference(left, right):
    return [[x - y for x, y in zip(a, b)] for a, b in zip(left, right)]

A1 = [[int(i == j) for j in range(4)] for i in range(8)]

A2 = [[int(i == j + 4) for j in range(4)] for i in range(8)]

B1 = [[1, 0, 0, 0, 0, 1, 0, 0]]

B2 = [[0, 0, 1, 0, 0, 0, 0, 1]]

def differential(vector):
    assert len(vector) == 81
    p = reshape(vector[:16], 4, 4)
    r = reshape(vector[16:80], 8, 8)
    t = vector[80]
    parts = [difference(multiply(r, a), multiply(a, p)) for a in (A1, A2)]
    parts += [difference([[t * x for x in b[0]]], multiply(b, r))
              for b in (B1, B2)]
    return [value for part in parts for value in flatten(part)]

def inverse_at_t_zero(vector):
    """Recover (P,R) integrally from (U1,U2,v1,v2) when t=0."""
    assert len(vector) == 80
    u1 = reshape(vector[:32], 8, 4)
    u2 = reshape(vector[32:64], 8, 4)
    v1, v2 = vector[64:72], vector[72:80]
    u = [left + right for left, right in zip(u1, u2)]
    w1 = [-v - z for v, z in zip(v1, multiply(B1, u)[0])]
    w2 = [-v - z for v, z in zip(v2, multiply(B2, u)[0])]
    p = [w1[:4], w1[4:], w2[:4], w2[4:]]
    r = [row[:] for row in u]
    for block in (0, 4):
        for i in range(4):
            for j in range(4):
                r[block + i][block + j] += p[i][j]
    return flatten(p) + flatten(r)

def matrix_of_linear_map(function, domain_dimension):
    columns = []
    for j in range(domain_dimension):
        vector = [0] * domain_dimension
        vector[j] = 1
        columns.append(function(vector))
    return [list(row) for row in zip(*columns)]

def bareiss(matrix):
    """Fraction-free elimination; every exact division is asserted."""
    a = [row[:] for row in matrix]
    n = len(a)
    assert all(len(row) == n for row in a)
    previous = sign = 1
    divisions = 0
    ledger = []
    for k in range(n - 1):
        row = next((i for i in range(k, n) if a[i][k] != 0), None)
        if row is None:
            return 0, ledger, divisions
        if row != k:
            a[k], a[row] = a[row], a[k]
            sign = -sign
        pivot = a[k][k]
        ledger.append({"step": k + 1, "pivot_row_before_swap": row + 1,
                       "pivot": pivot, "divisor": previous,
                       "cumulative_row_swap_sign": sign})
        for i in range(k + 1, n):
            coefficient = a[i][k]
            for j in range(k + 1, n):
                numerator = pivot * a[i][j] - coefficient * a[k][j]
                quotient, remainder = divmod(numerator, previous)
                assert remainder == 0
                a[i][j] = quotient
                divisions += 1
            a[i][k] = 0
        previous = pivot
    determinant = sign * a[-1][-1]
    ledger.append({"final_diagonal": a[-1][-1], "row_swap_sign": sign,
                   "determinant": determinant})
    return determinant, ledger, divisions

J = matrix_of_linear_map(differential, 81)
J0 = [row[:80] for row in J]
S = matrix_of_linear_map(inverse_at_t_zero, 80)
I = [[int(i == j) for j in range(80)] for i in range(80)]
assert multiply(J0, S) == I
assert multiply(S, J0) == I
det, ledger, divisions = bareiss(J0)
assert det == 1
scalar = [int(i == j) for size in (4, 8, 1)
          for i in range(size) for j in range(size)]
assert differential(scalar) == [0] * 80
assert len(J) == 80 and all(len(row) == 81 for row in J)
assert sum(x != 0 for row in J for x in row) == 132
print({"shape": (80, 81), "nonzero_entries": 132,
       "determinant": det, "left_inverse": True,
       "right_inverse": True, "exact_divisions": divisions})
\end{lstlisting}

\end{document}